\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,tabularx,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[unicode]{hyperref}
\usepackage{xurl,placeins}
\hypersetup{
  pdftitle={Sign changes and counting profiles for Turan determinants of Apery-like polynomials},
  pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
  pdfkeywords={Turan inequalities, Apery-like polynomials, Hankel minors, logarithmic density, three-term recurrences}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Sign changes of Tur\'an determinants]{Sign changes and counting profiles for Tur\'an determinants of Ap\'ery-like polynomials}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 25, 2026}
\definecolor{externalgreen}{RGB}{0,100,60}
\hypersetup{colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=externalgreen}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\begin{abstract}
We classify the signs of the Tur\'an determinants of two Ap\'ery-like
polynomial families on the real line. For the two recurrences the respective
thresholds are $-1$ and $-1/8$. Between each threshold and $1/2$, the
determinants of every nonzero real solution take both signs infinitely often. We compute the logarithmic densities
and the full interval of subsequential ordinary densities. The counting
functions have explicit periodic profiles in the logarithm of the
cutoff. We extend the profiles to variable sublinear gaps and determine
the limiting regimes for convergent gap-to-index ratios. Given any prescribed
scale at least as large as the index, one can choose equal gaps comparable
to that scale and realize any prescribed signs with at most logarithmically
many exceptions up to the counting cutoff. At $x=1/2$ every nonzero real
solution has a negative determinant eventually, uniformly in both positive gaps. On $[1/2,1)$
we construct probability measures that give strict positivity of every Hankel
minor, including a continuous family with real exponents and beta-type
weights. We determine the exact domain of these integrals. The parameters
admitting a positive moment measure on the whole real line form
precisely the closed interval $[1/2,1]$.
We also give a recurrence proof of the two strict half-line inequalities
in Sun's Conjecture~5.2, also addressed in a public Lean development.
For sublinear gaps we prove uniform counting profiles on
arithmetic progressions of modulus $q=o(N)$ up to index $N$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction and main results}
For a real sequence $f=(f_n)_{n\ge0}$ its Tur\'an determinant at
$n\ge1$ is $\Delta_n(f)=f_n^2-f_{n-1}f_{n+1}$.
For $S\subseteq\{1,2,\ldots\}$, write $A_S(N)=\#\{n\in S:n\le N\}$.
Its natural density is the limit of $A_S(N)/N$ and its logarithmic density
is the limit of $(\log N)^{-1}\sum_{n\le N,\ n\in S}n^{-1}$, whenever the
corresponding limit exists. A subsequential ordinary density is any limit
of $A_S(N_j)/N_j$ along integers $N_j\to\infty$. We study how the sign
of $\Delta_n$ depends on the real parameter $x$ in two families introduced in
the study of Ap\'ery-like numbers. The principal question here concerns
the intervals where no sign holds uniformly in $n$. There, even the
proportion of indices with a given sign depends asymptotically on
the observation scale.

The Ap\'ery-like polynomials $v_n$ are determined by $v_0(x)=1$, $v_1(x)=x$ and
\begin{equation}\label{eq:vrec}
 (n+1)^3 v_{n+1}(x)=(2n+1)(n(n+1)+x)v_n(x)-n^3v_{n-1}(x)\qquad(n\ge1).
\end{equation}
Alongside $v_n$ in \eqref{eq:vrec}, define $g_n$ by the following initial values and recurrence for $n\ge1$, as in Sun's
Conjecture~5.2~\cite[Abstract and Conjecture~5.2]{Sun2026}:
\begin{align}
 g_0(x)&=1,\qquad g_1(x)=\tfrac12(x+1),\notag\\
 (n+1)^2g_{n+1}(x)&=\left(2n(n+1)+\frac{x+1}{2}\right)g_n(x)-n^2g_{n-1}(x).
 \label{eq:grec}
\end{align}
At fixed $x$, a nonzero real solution of either recurrence means the
sequence obtained by using an arbitrary initial pair
$(f_0,f_1)\in\mathbb R^2\setminus\{(0,0)\}$ at indices zero and one
and imposing the indicated recurrence for $n\ge1$.
The symbols $g_n(x),v_n(x)$ refer to the particular initial data above.

\begin{theorem}[Sun's Conjecture 5.2]
\label{thm:turan}
For every integer $n\ge1$ and real $x$ in the indicated range,
\begin{align}
 g_n(x)^2&>g_{n-1}(x)g_{n+1}(x) &&(x\le-1),
 \label{eq:gTuran}\\
 v_n(x)^2&>v_{n-1}(x)v_{n+1}(x) &&\left(x\le-\frac18\right).
 \label{eq:vTuran}
\end{align}
\end{theorem}

The public project dossier \cite{LeanTuran} records formal proofs of both clauses of Theorem~\ref{thm:turan}, including the endpoints, and identifies the two Lean declarations. We derive them from real-variable bounds on the recurrence and a parity argument at $x=-1$. The relation with Krasikov's bound for a monic recurrence \cite{Krasikov} is given in Section~\ref{sec:weighted-turan}. For $x\ge1/2$ the signs were determined earlier by Mao and Xiao in the variable $t$ with $x=2t(t+1)+1$. Their Theorems~3.2 and~3.6 \cite{MaoXiao2026} give the sign of $f_nf_{n+a+b}-f_{n+a}f_{n+b}$ for all $a,b\ge1$, where $f_n=g_n(x)$ or $f_n=v_n(x)$, when $-1<t<0$ and when $t\notin[-1,0]$; their Corollaries~3.3 and~3.7 are the case $a=b=1$. Appendix~\ref{sec:half-line} gives a direct proof. On $[1/2,1)$ it represents $f_n(x)$ as the moments of an explicit probability measure, which also gives the positivity of the Hankel minors of every order $r\ge3$. Conversely, the sign classification determines exactly when the sequences
are moments of a positive measure on $\mathbb R$.
Corollary~\ref{cor:moment-domain} gives this characterization, and
Theorem~\ref{thm:continuous-minors} extends the minors to real row and
column exponents throughout their joint domain of integration.

\begin{corollary}[The real sign classification]\label{cor:real-classification}
Put $\tau_g=-1$ and $\tau_v=-1/8$. For $f=g$ or $f=v$, let
$\Delta_n(f;x)=f_n(x)^2-f_{n-1}(x)f_{n+1}(x)$.
\[
\begin{array}{c|l}
\text{range of }x &\text{sign of }\Delta_n(f;x)\\ \hline
x\le\tau_f & \text{positive for every }n\ge1\\
\tau_f<x<1/2 &\text{positive and negative for infinitely many }n\text{ each}\\
1/2\le x<1 &\text{negative for every }n\ge1\\
x=1 &\text{zero for every }n\ge1\\
x>1 &\text{positive for every }n\ge1 .
\end{array}
\]
The two signs in the second row have the logarithmic densities given in Proposition~\ref{prop:oscillatory}, and neither has a natural density (Corollary~\ref{cor:no-natural-density}). Theorem~\ref{thm:turan-counting-profile} determines the full interval of ordinary subsequential densities and the counting function for sublinear gaps. In the third row every minor of the Hankel matrix $(f_{i+j}(x))_{i,j\ge0}$ is strictly positive (Proposition~\ref{prop:hankel}).
\end{corollary}

Proposition~\ref{prop:all-initial-turan} determines the exact intervals
when one requires the same sign for all initial data of each recurrence.
Corollary~\ref{cor:turan-arbitrary-gaps} shows that on every prescribed
scale at least linear, equal gaps comparable to that scale can realize
any chosen pattern of signs with $O(\log(2N))$ exceptions up to $N$.

At the endpoint $x=1/2$, Proposition~\ref{prop:turan-repeated-root}
uses the repeated indicial root to obtain one starting index for all
positive gaps for each nonzero real solution.
Proposition~\ref{prop:turan-real-roots} completes the eventual sign
analysis for $x>1/2$, including arbitrary data at $x=1$ and the
one-dimensional space with the exceptional sign for $x>1$.

\subsection{Proof strategy}
Sections~\ref{sec:weighted-turan}--\ref{sec:turan-v} normalize the
recurrences to monic form. A discriminant controls the central interval,
a ratio estimate controls the right tail, and a parity argument
rules out equality at the remaining endpoint.
Section~\ref{sec:sharp-turan} treats the intervening intervals.
It follows the solution and its first difference simultaneously,
so that subtracting two nearly equal products preserves the sign
information. The resulting phase is linear in $\log n$. Its zeros
determine the counting profiles for moving gaps in
Section~\ref{sec:turan-counting-profile}.
Appendix~\ref{sec:half-line} proves the classification for $x\ge1/2$
directly, using a positive measure below $1$ and ratios above it.

\smallskip
\begin{center}
\begin{tikzpicture}[box/.style={draw=blue!55!black,rounded corners=2pt,
minimum height=10mm,text width=4.44cm,align=center,inner sep=3pt,
font=\footnotesize},flow/.style={-{Stealth[length=1.7mm]},blue!65!black}]
\node[box,fill=blue!3] (w) at (0,0) {Weighted determinant\\Section~\ref{sec:weighted-turan}};
\node[box,fill=blue!6] (r) at (0,-1.47) {The two recurrences\\Sections~\ref{sec:turan-g} and \ref{sec:turan-v}};
\node[box,fill=blue!10] (t) at (0,-2.94) {Strict inequalities\\Theorem~\ref{thm:turan}};
\node[box,fill=blue!3] (p) at (5.12,0) {Phase of the solution\\Proposition~\ref{prop:oscillatory}};
\node[box,fill=blue!6] (g) at (5.12,-1.47) {Sublinear gaps\\Theorem~\ref{thm:turan-counting-profile}};
\node[box,fill=blue!6] (a) at (5.12,-2.94) {Residue classes\\Corollary~\ref{cor:ap-profile}};
\node[box,fill=blue!3] (i) at (10.24,0) {Convolution formulas\\Lemma~\ref{lem:conv}};
\node[box,fill=blue!6] (h) at (10.24,-1.47) {Moments and Hankel minors\\Proposition~\ref{prop:hankel}};
\node[box,fill=blue!6] (q) at (10.24,-2.94) {The range ${x>1}$\\Proposition~\ref{prop:xbig}};
\node[box,fill=blue!10] (c) at (2.56,-4.41) {Real sign classification\\Corollary~\ref{cor:real-classification}};
\node[box,fill=blue!10] (m) at (10.24,-4.41) {Moment measures\\Corollary~\ref{cor:moment-domain}};
\draw[flow] (w)--(r); \draw[flow] (r)--(t);
\draw[flow] (p)--(g); \draw[flow] (g)--(a);
\draw[flow] (i)--(h);
\draw[flow] ([xshift=11mm]t.south)--([xshift=11mm]t.south|-c.north);
\draw[flow] (p.west)-|(c.north);
\draw[flow] (h.west)--++(-.23,0)|-([yshift=1.6mm]c.east);
\draw (q.west)[blue!65!black]--++(-.23,0);
\draw[flow] (h.east)--++(.25,0)|-(m.east);
\draw[flow] ([yshift=-1.6mm]c.east)--([yshift=-1.6mm]m.west);
\end{tikzpicture}
\end{center}
An arrow from one box to another means that a proof in the second
uses the first. Uses that already follow from a chain of arrows are not
always drawn separately.

\section{Positivity of a weighted Tur\'an determinant}\label{sec:weighted-turan}
Under $y=-x$, the ranges in Theorem~\ref{thm:turan} become $y\ge1$ for $g_n$ and
$y\ge1/8$ for $v_n$. For either sequence $f_n$, choose $c_n>0$ so that
$q_n(y)=(-1)^n c_n f_n(-y)$ has leading coefficient one. Since
$(-1)^{n-1}(-1)^{n+1}=1$, the original determinant satisfies
\[
 c_n^2\bigl(f_n(-y)^2-f_{n-1}(-y)f_{n+1}(-y)\bigr)
   = q_n(y)^2-\frac{c_n^2}{c_{n-1}c_{n+1}}q_{n-1}(y)q_{n+1}(y).
\]
Consider the monic recurrence with $b_k,y\in\mathbb R$,
\begin{equation}
 q_{k+1}(y)=(y-b_k)q_k(y)-a_k^2q_{k-1}(y),
 \qquad q_{-1}=0,\quad q_0=1,
 \label{eq:monic}
\end{equation}
for $k\ge0$, with $a_0=0$ and $a_k>0$ for $k\ge1$.  Fix $n\ge1$ and $0<\eta_n\le1$, and set
\begin{equation}
 \mathscr D_n(y)=q_n(y)^2-\eta_nq_{n-1}(y)q_{n+1}(y).
 \label{eq:weightedD}
\end{equation}
Eliminating $q_{n+1}$ by \eqref{eq:monic} gives
\begin{equation}
 \mathscr D_n=q_n^2-\eta_n(y-b_n)q_{n-1}q_n+\eta_na_n^2q_{n-1}^2.
 \label{eq:Dquadratic}
\end{equation}
The interval on which this quadratic form is positive definite has radius
\begin{equation}
 R_n=\frac{2a_n}{\sqrt{\eta_n}}.
 \label{eq:R}
\end{equation}
Completing the square in \eqref{eq:Dquadratic} gives
\[
 \mathscr D_n
 =\left(q_n-\tfrac12\eta_n(y-b_n)q_{n-1}\right)^2
  +\frac{\eta_n^2}{4}\bigl(R_n^2-(y-b_n)^2\bigr)q_{n-1}^2.
\]
Its discriminant is $\eta_n^2((y-b_n)^2-R_n^2)$. For
$|y-b_n|<R_n$, both squares can vanish only if
$q_n(y)=q_{n-1}(y)=0$. The recurrence would then give $q_{n-2}(y)=0$
when $n\ge2$, since $a_{n-1}>0$. Repeating this argument forces
$q_0(y)=0$, contrary to $q_0=1$. We have proved
\begin{equation}
 |y-b_n|<R_n\quad\Longrightarrow\quad \mathscr D_n(y)>0.
 \label{eq:central}
\end{equation}
At $y=b_n\pm R_n$, only the square remains. The polynomials on each
right-hand side are evaluated at the indicated endpoint.
\begin{align}
 \mathscr D_n(b_n-R_n)&=(q_n+a_n\sqrt{\eta_n}\,q_{n-1})^2,
 \label{eq:leftsquare}\\
 \mathscr D_n(b_n+R_n)&=(q_n-a_n\sqrt{\eta_n}\,q_{n-1})^2.
 \label{eq:rightsquare}
\end{align}
For nondecreasing $a_k,b_k$, Krasikov's Theorem~8
\cite{Krasikov} gives $\Delta_n=q_n^2-q_{n-1}q_{n+1}\ge0$ on
$y\ge b_n-2a_n$. Indeed, writing $p_j$ for the polynomials in Krasikov's normalization,
the coefficient of $p_{n-1}p_{n+1}$ in his quadratic operator $S_2$ is $-(d_n/d_{n+1})(a_{n+1}/a_n)$, where
$d_k$ denotes Krasikov's normalization parameter (written $c_k$ in
\cite[Eq.~(13)]{Krasikov}). The monic choice $d_k=a_k$ gives coefficient
$-1$. When $0<\eta_n<1$, to pass from $\Delta_n\ge0$ to strictness, write
$\mathscr D_n=(1-\eta_n)q_n^2+\eta_n\Delta_n$. If $q_n\ne0$, the first
summand is positive. If $q_n=0$, \eqref{eq:Dquadratic} gives
$\mathscr D_n=\eta_na_n^2q_{n-1}^2>0$. Since $R_n>2a_n$, Krasikov's
interval and \eqref{eq:central} together cover every $y>b_n-R_n$.
If the desired half-line begins at $b_n-R_n$, its endpoint still requires
the nonvanishing in \eqref{eq:leftsquare}.

For a direct proof on $y\ge b_n+R_n$, we bound $q_{n-1}/q_n$ in
\eqref{eq:Dquadratic}. The recurrence sends a ratio $m$ to
$1/(y-b_k-a_k^2m)$. The quadratic in the following lemma is the
fixed-point equation for this map at index $k-1$.

\begin{lemma}[Continued-fraction bound]
\label{lem:cf}
Assume that $a_k$ and $b_k$ are nondecreasing.  Fix $n\ge2$ and suppose
\begin{equation}
 y\ge b_{n-1}+2a_{n-1}.
 \label{eq:prevthreshold}
\end{equation}
Then $q_k(y)>0$ for $0\le k\le n$. For $1\le k\le n$ put $m_k=q_{k-1}(y)/q_k(y)$. These ratios satisfy
\begin{equation}
 0<m_k\le M_k,\qquad m_k<M_k\quad(2\le k\le n),
 \label{eq:mk}
\end{equation}
where $M_1=(y-b_0)^{-1}$ and, for $2\le k\le n$, $M_k$ is the smaller
of the two real roots, counted with multiplicity, of
\begin{equation}
 a_{k-1}^2M^2-(y-b_{k-1})M+1=0.
 \label{eq:Mroot}
\end{equation}
\end{lemma}

\begin{proof}
Condition \eqref{eq:prevthreshold} gives $y>b_0$ because
$b_{n-1}\ge b_0$ and $a_{n-1}>0$. Hence $M_1>0$. Also
\[
 y-b_{k-1}\ge b_{n-1}+2a_{n-1}-b_{k-1}\ge2a_{k-1}
 \qquad(1\le k\le n),
\]
so every quadratic in \eqref{eq:Mroot} has real roots. Rationalizing the smaller root gives
\[
 M_k=\frac{2}{y-b_{k-1}+\sqrt{(y-b_{k-1})^2-4a_{k-1}^2}}.
\]
This also gives $M_1$ since $a_0=0$. As $b_{k-1}$ and $a_{k-1}$
increase weakly, the positive denominator decreases weakly. Thus $M_k\le M_{k+1}$ for $k<n$. In the first step
the increase from $a_0=0$ to $a_1>0$ makes the denominator strictly
smaller, so $M_1<M_2$.
The base case is $q_0=1$, $q_1=y-b_0>0$ and $m_1=M_1$.
Suppose $1\le k<n$, $q_k>0$ and $0<m_k\le M_k$. By
\eqref{eq:Mroot} at $k+1$ and $M_k\le M_{k+1}$,
\[
 \frac{q_{k+1}}{q_k}
    =y-b_k-a_k^2m_k
    \ge y-b_k-a_k^2M_{k+1}=\frac{1}{M_{k+1}}>0.
\]
The inequality is strict at $k=1$ because $m_1=M_1<M_2$ and $a_1>0$.
If $m_k<M_k$, then $m_k<M_{k+1}$ and $a_k>0$, so it remains strict.
Inversion now gives $q_{k+1}>0$ and $0<m_{k+1}<M_{k+1}$ at each step.
\end{proof}

\begin{lemma}[Positivity for \(y\ge b_n+R_n\)]
\label{lem:righttail}
Let $a_0,\ldots,a_n$ and $b_0,\ldots,b_n$ be nondecreasing,
with $a_0=0$ and $a_k>0$ for $k\ge1$. Fix $n\ge1$ and
$0<\eta_n\le1$. Then $\mathscr D_n(y)>0$ for $y\ge b_n+R_n$.
Combining this with \eqref{eq:central} gives strict positivity for
all $y>b_n-R_n$.
\end{lemma}

\begin{proof}
Set $t$ equal to the smaller root of
\[
 \eta_n a_n^2 t^2-\eta_n(y-b_n)t+1=0 .
\]
Both roots are real because $y-b_n\ge R_n=2a_n/\sqrt{\eta_n}$.
Their sum and product are positive, so $t>0$. As $b_n+R_n\ge
b_{n-1}+2a_{n-1}$, Lemma~\ref{lem:cf} applies when $n\ge2$.
To compare its bound with $t$, put
$F_n(z)=a_{n-1}^2z^2-(y-b_{n-1})z+1$. Dividing the equation
for $t$ by $\eta_n$ gives
\[
 F_n(t)=1-\eta_n^{-1}
 +(a_{n-1}^2-a_n^2)t^2+(b_{n-1}-b_n)t\le0 .
\]
For $n\ge2$ this places $t$ in the closed interval between the
roots of $F_n$. Hence $0<m_n<M_n\le t$ and $q_n>0$. For $n=1$,
$y\ge b_1+R_1>b_0$ and $F_1(t)=1-(y-b_0)t<0$ because the term
$-a_1^2t^2$ in the display is strictly negative. Thus
$q_1=y-b_0>0$ and $0<m_1=1/(y-b_0)<t$ as well.
Finally \eqref{eq:Dquadratic} gives
\[
 \frac{\mathscr D_n(y)}{q_n(y)^2}
 =1-\eta_n(y-b_n)m_n+\eta_n a_n^2m_n^2>0 .
\]
Indeed this upward-opening quadratic has value $1$ at zero and
its first root is $t>m_n$, even at the double-root endpoint.
\end{proof}

The upper weight $1$ is sharp for a half-line extending to $+\infty$.
Since $q_k(y)=y^k+O(y^{k-1})$ for $k\ge1$ and $q_0=1$, the coefficient
of $y^{2n}$ in $\mathscr D_n$ is $1-\eta_n$. A weight $\eta_n>1$ therefore
makes the determinant negative for all sufficiently large $y$.
The left boundary can genuinely give equality in this general lemma.
Take $n=1$, $a_1=1$, $b_0=0$, $b_1=2/\sqrt{\eta_1}-\sqrt{\eta_1}$.
At $y=b_1-R_1=-\sqrt{\eta_1}$ one has $q_0=1$, $q_1=y$ and the
square in \eqref{eq:leftsquare} vanishes.

\section{The strict inequality for \texorpdfstring{$g_n$}{g}}\label{sec:turan-g}
For $g_n$ the required range is $y=-x\ge1$. Put
\begin{equation}
 Q_n(y)=(-1)^n2^n(n!)^2g_n(-y).
 \label{eq:Qdef}
\end{equation}
The successive scaling factors $c_n=2^n(n!)^2$ satisfy $c_{n+1}/c_n=2(n+1)^2$.
The initial values are $Q_0=1$ and $Q_1=y-1$. In \eqref{eq:grec},
substitute $x=-y$ and $g_j(-y)=(-1)^jQ_j(y)/c_j$. The coefficient of
$Q_n$ becomes $-2(2n(n+1)+(1-y)/2)=y-[4n(n+1)+1]$. The coefficient of
$Q_{n-1}$ is $-n^2 c_{n+1}/((n+1)^2c_{n-1})=-4n^4$. This gives the
monic recurrence
\begin{equation}
 Q_{n+1}(y)=\bigl(y-[4n(n+1)+1]\bigr)Q_n(y)-4n^4Q_{n-1}(y).
 \label{eq:Qrec}
\end{equation}
Comparing with \eqref{eq:monic} and using
$\eta_n=(c_n/c_{n-1})/(c_{n+1}/c_n)$, we obtain, for $n\ge1$,
\begin{equation}
 b_n=4n(n+1)+1,\qquad a_n=2n^2,\qquad
 \eta_n=\frac{n^2}{(n+1)^2},
 \label{eq:gparams}
\end{equation}
and
\begin{equation}
 [2^n(n!)^2]^2\bigl(g_n(-y)^2-g_{n-1}(-y)g_{n+1}(-y)\bigr)
 =Q_n^2-\eta_nQ_{n-1}Q_{n+1}.
 \label{eq:gscale}
\end{equation}
By \eqref{eq:R},
\begin{equation}
 R_n=4n(n+1),\qquad b_n-R_n=1,\qquad b_n+R_n=8n(n+1)+1.
 \label{eq:gwindow}
\end{equation}
The coefficient sequences are increasing, including $a_0=0,b_0=1$.
As $0<\eta_n<1$, Lemma~\ref{lem:righttail} now proves strict positivity
at every $y>1$ for every $n\ge1$.

At the remaining endpoint $y=1$, \eqref{eq:leftsquare} gives
\begin{equation}
 \mathscr D_n(1)=\left(Q_n(1)+\frac{2n^3}{n+1}Q_{n-1}(1)\right)^2.
 \label{eq:gendpoint}
\end{equation}
To decide whether the square can vanish, put $r_n=Q_n(1)$ and
$Z_n=2^{-n}r_n$. At $y=1$ recurrence \eqref{eq:Qrec} reads
$r_{n+1}=-4n(n+1)r_n-4n^4r_{n-1}$. Dividing by $2^{n+1}$ gives
\[
 Z_0=1,\qquad Z_1=0,\qquad
 Z_{n+1}=-2n(n+1)Z_n-n^4 Z_{n-1}.
\]
Induction shows $Z_n\in\mathbb Z$. For even $n$, reduction modulo $2$
gives $Z_{n+1}\equiv0$, and for odd $n$ it gives
$Z_{n+1}\equiv Z_{n-1}$. From the two initial values this yields
$Z_{2j}\equiv1$ and $Z_{2j+1}\equiv0$ for all $j\ge0$. It follows
that $(n+1)Z_n+n^3Z_{n-1}$ is odd. If $n$ is even the first term is
odd and the second is even, while for odd $n$ the second term is odd
and the first is even. Consequently
\[
 Q_n(1)+\frac{2n^3}{n+1}Q_{n-1}(1)
 =\frac{2^n}{n+1}\bigl((n+1)Z_n+n^3 Z_{n-1}\bigr)\ne0 .
\]
This parity argument occurs in the public formal proof \cite{LeanTuran}.
Together with \eqref{eq:gendpoint} and \eqref{eq:gscale} it proves
\eqref{eq:gTuran}, including the endpoint.

\section{The strict inequality for \texorpdfstring{$v_n$}{v}}\label{sec:turan-v}
For $v_n$ the required range is $y=-x\ge1/8$. Define
\begin{equation}
 P_n(y)=(-1)^n\frac{2^n(n!)^4}{(2n)!}v_n(-y).
 \label{eq:Pdef}
\end{equation}
Here the scaling factors $c_n=2^n(n!)^4/(2n)!$ satisfy
$c_{n+1}/c_n=(n+1)^3/(2n+1)$. Substituting $x=-y$ and
$v_j(-y)=(-1)^jP_j(y)/c_j$ into \eqref{eq:vrec} makes the coefficient
of $P_n$ equal to $y-n(n+1)$. The coefficient of $P_{n-1}$ is negative
and has magnitude
\[
 \frac{n^3}{(n+1)^3}\frac{c_{n+1}}{c_{n-1}}
   =\frac{n^3}{(n+1)^3}\frac{(n+1)^3}{2n+1}
       \frac{n^3}{2n-1}=\frac{n^6}{4n^2-1}.
\]
Thus $P_0=1$, $P_1=y$, and the monic recurrence for $n\ge1$ is
\begin{equation}
 P_{n+1}(y)=\bigl(y-n(n+1)\bigr)P_n(y)-\frac{n^6}{4n^2-1}P_{n-1}(y).
 \label{eq:Prec}
\end{equation}
Matching coefficients in \eqref{eq:monic} gives $b_0=a_0=0$.
For $n\ge1$ the recurrence coefficients and the weight
$\eta_n=c_n^2/(c_{n-1}c_{n+1})$ are
\begin{equation}
 b_n=n(n+1),\qquad a_n=\frac{n^3}{\sqrt{4n^2-1}},\qquad
 \eta_n=\frac{n^3(2n+1)}{(n+1)^3(2n-1)},
 \label{eq:vparams}
\end{equation}
and
\begin{align}
 &\left[\frac{2^n(n!)^4}{(2n)!}\right]^2
 \bigl(v_n(-y)^2-v_{n-1}(-y)v_{n+1}(-y)\bigr)\notag\\
 &\hspace{4cm}=P_n^2-\eta_nP_{n-1}P_{n+1}.
 \label{eq:vscale}
\end{align}
By \eqref{eq:R},
\begin{equation}
 R_n=\frac{2[n(n+1)]^{3/2}}{2n+1}.
 \label{eq:vR}
\end{equation}
Put $s=2n+1$ and $r=\sqrt{1-s^{-2}}$. Since $n(n+1)=(s^2-1)/4$,
we have $R_n=b_n r$. Rationalizing $b_n(1-r)$ gives
\begin{equation}
 b_n-R_n=\frac{r^2}{4(1+r)}<\frac18.
 \label{eq:vleft}
\end{equation}
The strict inequality follows from $0<r<1$ and
$2r^2-r-1=(2r+1)(r-1)<0$. Also $b_n+R_n>b_n\ge2$, so $1/8$ lies strictly inside this interval.

For $n\ge1$ we use Lemma~\ref{lem:righttail} on $[b_n+R_n,\infty)$.
Its weight condition $0<\eta_n<1$ follows from \eqref{eq:vparams} and
\begin{equation}
 (n+1)^3(2n-1)-n^3(2n+1)=4n^3+3n^2-n-1>0.
 \label{eq:eta}
\end{equation}
The positivity in \eqref{eq:eta} follows from $4n^3>n$ and $3n^2>1$
for $n\ge1$. Also $b_n=n(n+1)$ increases. For $a_n$, write $a_n=A(n)$
where $A(u)=u^3(4u^2-1)^{-1/2}$ for $u\ge1$. Differentiating gives
\[
 A'(u)=\frac{3u^2(4u^2-1)-4u^4}{(4u^2-1)^{3/2}}
 =\frac{u^2(8u^2-3)}{(4u^2-1)^{3/2}}>0 .
\]
Together with $a_0=0<a_1$, this gives the needed monotonicity.
As $b_n-R_n<1/8$, the last assertion of Lemma~\ref{lem:righttail}
applies to every $y\ge1/8$.
By \eqref{eq:vscale} this proves \eqref{eq:vTuran}, completing
Theorem~\ref{thm:turan}.

\section{Where the Tur\'an determinants change sign}\label{sec:sharp-turan}
In this section a real solution means the sequence determined by arbitrary
real initial values $(f_0,f_1)$ and either recurrence at a fixed real
parameter $x$. It is nonzero when $(f_0,f_1)\ne(0,0)$. Recall that
$\Delta_n(f)=f_n^2-f_{n-1}f_{n+1}$ for $n\ge1$. The polynomial
solutions specified in the introduction are particular choices of these data.

\begin{proposition}[Exact intervals for all initial data]\label{prop:all-initial-turan}
The following are the exact sets of parameters for which the indicated sign
holds at every index $n\ge1$ for every nonzero real solution.
\[
\begin{array}{c|c|c}
 &\Delta_n(f)\ge0&\Delta_n(f)>0\\ \hline
 \eqref{eq:grec}&[-17,-1]&(-17,-1)\\[2pt]
 \eqref{eq:vrec}&[-2-4\sqrt2/3,-1/8]&(-2-4\sqrt2/3,-1/8]
\end{array}
\]
\end{proposition}
\begin{proof}
At each fixed $n\ge1$ the pair $(f_{n-1},f_n)$ ranges over all of
$\mathbb R^2$. Indeed the map from this pair to $(f_n,f_{n+1})$ has
determinant $(n/(n+1))^2$ for \eqref{eq:grec} and $(n/(n+1))^3$
for \eqref{eq:vrec}. All coefficient rescalings in Sections
\ref{sec:turan-g} and \ref{sec:turan-v} are nonzero. Consequently the
square completion following \eqref{eq:Dquadratic} tests the sign on all
initial data at this index. For $y=-x$ this form is positive definite
on $|y-b_n|<R_n$, positive semidefinite with a one-dimensional kernel
on $|y-b_n|=R_n$, and indefinite on $|y-b_n|>R_n$. To see the last case,
take $q_{n-1}=1$, $q_n=\eta_n(y-b_n)/2$ to make the form negative,
and $q_{n-1}=0$, $q_n=1$ to make it positive.

For \eqref{eq:grec} the closed intervals in $x$ are
$[-8n(n+1)-1,-1]$ by \eqref{eq:gwindow}. The largest left endpoint
is $-17$ at $n=1$ and the right endpoint is attained for every $n$.
For \eqref{eq:vrec}, put $h_n=n(n+1)$ and
$r_n=2\sqrt{h_n}/(2n+1)=\sqrt{1-(2n+1)^{-2}}$.
The endpoints in $x$ are
\[
 -h_n(1+r_n),\qquad
 -h_n(1-r_n)=-\frac{r_n^2}{4(1+r_n)}.
\]
The left endpoint decreases with $n$, starting at $-2-4\sqrt2/3$.
The function $r^2/(4(1+r))$ has positive derivative
$r(2+r)/(4(1+r)^2)$ for $r>0$. Since $r_n\uparrow1$, the right
endpoint decreases strictly to $-1/8$ and never attains it. Intersecting
the open or closed intervals gives the two columns above.
\end{proof}

For the polynomial initial data the inequalities in Theorem~\ref{thm:turan} have optimal left half-lines.
Immediately to the right of each endpoint the sign oscillates with $n$.
The logarithmic phases of the two polynomial solutions also occur in classical asymptotic expansions. Put $\vartheta^2=(1-2x)/4$. The continuous dual Hahn polynomial $S_n$ of \cite[\S9.3]{KLS2010}, with all three parameters equal to $1/2$, gives
\[
 g_n(x)=\frac{S_n(\vartheta^2;1/2,1/2,1/2)}{(n!)^2}.
\]
In the convention of \cite[\S9.3]{KLS2010}, writing
$G_n=S_n(\vartheta^2;1/2,1/2,1/2)/(n!)^2$ gives $G_0=1$,
$G_1=3/4-\vartheta^2=(1+x)/2$ and
\[
 (n+1)^2G_{n+1}=\big((n+1)^2+n^2-1/4-\vartheta^2\big)G_n-n^2G_{n-1}.
\]
The middle coefficient is $2n(n+1)+(1+x)/2$, so equality with $g_n(x)$
follows by induction. There is a parallel identification for the Wilson
polynomials $W_n$ in the convention of \cite[\S9.1]{KLS2010}. Set
$J_n=W_n(\vartheta^2;1/2,1/2,1/2,1/2)/(n!)^3$. Their normalized recurrence is
\[
 -(1/4+\vartheta^2)J_n =
 \mathfrak a_n(J_{n+1}-J_n)+\mathfrak c_n(J_{n-1}-J_n),\qquad
 \mathfrak a_n=\frac{(n+1)^3}{2(2n+1)},\quad \mathfrak c_n=\frac{n^3}{2(2n+1)}.
\]
At $n=0$ the last term vanishes and $J_0=1$ gives
$J_1=1-2(1/4+\vartheta^2)=x$. Multiplying by $2(2n+1)$, the middle
coefficient is
$(n+1)^3+n^3-2(2n+1)(1/4+\vartheta^2)
=(2n+1)(n(n+1)+x)$. Thus $J_n=v_n(x)$ by \eqref{eq:vrec}.
For $x<1/2$ choose $\vartheta>0$. The phases are $\vartheta\log n$ for $g_n$ by \cite[Eq.~(80)]{LongDaiLiWang} and $2\vartheta\log n$ for $v_n$ by the Wilson expansion \cite[Theorem~1, Eq.~(2.6)]{LiWangWong}. We derive the simultaneous behavior of a solution and its first difference directly from each recurrence.

\begin{proposition}[Signs in the intermediate intervals]\label{prop:oscillatory}
Use $(d,\lambda)=(1,(x-1)/2)$ for recurrence~\eqref{eq:grec} and
$(d,\lambda)=(2,2(x-1))$ for recurrence~\eqref{eq:vrec}. Let
$\tau=-1$ in the first case and $\tau=-1/8$ in the second. If
$\tau<x<1/2$, then every nonzero real solution has infinitely many
strictly positive and infinitely many strictly negative determinants.
More precisely, put
\[
 \sigma=-d/2,\qquad \nu=\sqrt{-\lambda-d^2/4},\qquad
 \mu=\nu^2+\sigma/2,\qquad R=\tfrac12\sqrt{\sigma^2+\nu^2}.
\]
For a subset $S$ of the positive integers, its logarithmic density is
$\lim_{N\to\infty}(\log N)^{-1}\sum_{n\le N,\,n\in S}1/n$ when this
limit exists. The logarithmic densities of $\{n:\Delta_n(f)<0\}$ and
$\{n:\Delta_n(f)>0\}$ are respectively
\[
 \frac{1}{\pi}\arccos\frac{\mu}{R}
 \quad\hbox{and}\quad
 1-\frac{1}{\pi}\arccos\frac{\mu}{R}.
\]
\end{proposition}

\begin{proof}
Let $z_n=n(f_n-f_{n-1})$ and $u_n=(f_n,z_n)^{\mathsf T}$ for $n\ge1$.
Subtracting the constant-solution part of each recurrence yields
\[
 z_{n+1}=
 \begin{cases}
 \dfrac{n}{n+1}z_n+\dfrac{x-1}{2(n+1)}f_n,& f\text{ solves }\eqref{eq:grec},\\[5pt]
 \dfrac{n^2}{(n+1)^2}z_n+\dfrac{(2n+1)(x-1)}{(n+1)^2}f_n,&
 f\text{ solves }\eqref{eq:vrec}.
 \end{cases}
 \qquad f_{n+1}=f_n+\dfrac{z_{n+1}}{n+1}.
\]
Write $k_n=(n/(n+1))^d$ for the coefficient of $z_n$ and
$c_n$ for the coefficient of $f_n$ in the displayed formula for $z_{n+1}$.
Then $k_n=1-d/n+O(n^{-2})$, $c_n=\lambda/n+O_x(n^{-2})$, and
\[
 u_{n+1}=T_nu_n,\qquad
 T_n=\begin{pmatrix}1+c_n/(n+1)&k_n/(n+1)\\c_n&k_n\end{pmatrix},
 \qquad \det T_n=k_n>0.
\]
Inserting the two coefficient expansions entry by entry gives
\[
 T_n=I+\mathsf A/n+O_x(n^{-2}),\qquad
 \mathsf A=\begin{pmatrix}0&1\\ \lambda&-d\end{pmatrix}.
\]
All matrix estimates use a fixed norm. The eigenvalues of $\mathsf A$ are
$\sigma\pm i\nu$, and $\nu>0$ precisely for $x<1/2$ in both families.
For $x<1/2$ there is a real invertible matrix $S$ such that
$n^{\mathsf A}=\exp(\mathsf A\log n)=n^\sigma S\mathcal R_{\nu\log n}S^{-1}$, where
$\mathcal R_\theta$ is planar rotation by angle $\theta$. In particular,
$n^{-\sigma}\|n^{\mathsf A}\|$ and $n^\sigma\|n^{-\mathsf A}\|$ are bounded.

Set $w_n=n^{-\mathsf A}u_n$. Its successive matrices satisfy
\[
 w_{n+1}=(I+E_n)w_n,\qquad
 I+E_n=(n+1)^{-\mathsf A}T_n n^{\mathsf A},\qquad \|E_n\|=O_x(n^{-2}).
\]
Indeed $(1+1/n)^{-\mathsf A}=I-\mathsf A/n+O_x(n^{-2})$, and conjugation by $n^{\mathsf A}$
has bounded norm. More explicitly, for
$T_n=I+\mathsf A/n+U_n$, $\|U_n\|=O_x(n^{-2})$, the two linear terms in
$(1+1/n)^{-\mathsf A}T_n$ cancel. Conjugating its remaining error
multiplies the norm by at most $\|n^{-\mathsf A}\|\,\|n^{\mathsf A}\|=O_x(1)$.
The partial products of the matrices $I+E_n$ are bounded by $\prod_n(1+\|E_n\|)$ and the change
after index $N$ is $O_x(\sum_{n\ge N}n^{-2})=O_x(N^{-1})$.
The products consequently converge. Their limit is invertible because all factors are invertible and,
for large $n$, $(I+E_n)^{-1}=I+O_x(n^{-2})$ gives the same bound for
the inverse products. In particular, if $P_n$ denotes a partial product
and $P_n\to P$, then $\|P_n v\|\ge \|v\|/\sup_j\|P_j^{-1}\|$ for
every vector $v$. Taking the limit shows that $P$ has trivial kernel. Hence $w_n=w_\infty+O_{x,f}(1/n)$ with
$w_\infty\ne0$ for every nonzero real solution.

The eigenvector for $\sigma+i\nu$ is $(1,\sigma+i\nu)^{\mathsf T}$.
Taking real parts of the eigenvector expansion of $n^{\mathsf A}w_\infty$,
we obtain constants $H>0$, $\phi\in\mathbb R$ such that, with
$\theta_n=\nu\log n+\phi$,
\[
 n^{-\sigma}u_n=
 H\bigl(\cos\theta_n,\,
   \sigma\cos\theta_n-\nu\sin\theta_n\bigr)^{\mathsf T}
 +O_{x,f}(n^{-1}).
\]
Use $f_{n-1}=f_n-z_n/n$ and $f_{n+1}=f_n+z_{n+1}/(n+1)$ in
$\Delta_n(f)$. The exact product is
\[
 n^2\Delta_n(f)=
 \frac{n}{n+1}z_nz_{n+1}
 +nf_n\left(z_n-\frac{n}{n+1}z_{n+1}\right).
\]
Since $z_{n+1}=z_n+(\lambda f_n-dz_n)/n+O_x(\|u_n\|/n^2)$, this gives
\[
 n^2\Delta_n(f)=Q(f_n,z_n)+O_x(\|u_n\|^2/n),
 \qquad Q(y,z)=z^2+(d+1)yz-\lambda y^2.
\]
To evaluate $Q$, write $c=\cos\theta_n$, $s=\sin\theta_n$.
The relation $(\sigma+i\nu)^2+d(\sigma+i\nu)-\lambda=0$ gives
$2\sigma+d=0$, $\sigma^2+d\sigma-\lambda=\nu^2$. Consequently
\begin{align*}
 Q(c,\sigma c-\nu s)
 &=\bigl(\sigma^2+(d+1)\sigma-\lambda\bigr)c^2
   -(2\sigma+d+1)\nu cs+\nu^2s^2\\
 &=(\nu^2+\sigma)c^2-\nu cs+\nu^2s^2
   =\nu^2+\sigma c^2-\nu cs.
\end{align*}
The error $O_{x,f}(n^{-1})$ in the normalized vector changes its bounded
quadratic form by $O_{x,f}(n^{-1})$. We obtain
\[
 \frac{n^{2-2\sigma}}{H^2}\Delta_n(f)
 =\nu^2+\sigma\cos^2\theta_n-\nu\cos\theta_n\sin\theta_n+O_{x,f}(1/n).
\]
Using $c^2=(1+\cos(2\theta_n))/2$ and $cs=\sin(2\theta_n)/2$
gives the trigonometric polynomial
$\mu+(\sigma/2)\cos(2\theta_n)-(\nu/2)\sin(2\theta_n)$, of amplitude $R$.
The exact relation
\[
 \mu^2-R^2=\nu^2(\nu^2+\sigma-1/4)
            =\nu^2\bigl(-\lambda-(d+1)^2/4\bigr)
\]
shows that $|\mu|<R$ if and only if $x>\tau$ in the range $x<1/2$.

For completeness, the phases $\theta_n$ are uniformly distributed
modulo $2\pi$ with weights $1/n$. For any nonzero integer $k$, comparison
of $\sum_{n\le N}n^{-1+ik\nu}$ with $\int_1^N u^{-1+ik\nu}\,du$
gives $O_{k,\nu}(1)$: the integral is bounded and the derivative of its
integrand is bounded by $|{-1+ik\nu}|u^{-2}$. Dividing by $\log N$,
approximating continuous periodic functions by trigonometric polynomials,
and bounding indicators of intervals by continuous functions gives the
claimed distribution. The zeros of the trigonometric polynomial are
finite modulo $2\pi$. Removing arbitrarily small neighborhoods of those
zeros makes the $O_{x,f}(1/n)$ term irrelevant to the sign. The proportion
of a period for which $\mu+R\cos(2\theta+\psi)<0$, for any real phase
$\psi$, is $\pi^{-1}\arccos(\mu/R)$. This proves the density formulas.
\end{proof}

The logarithmic weight in Proposition~\ref{prop:oscillatory} cannot be
replaced by the uniform one.

The natural density of $S\subseteq\mathbb Z_{\ge1}$ is
$\lim_{N\to\infty}\#(S\cap[1,N])/N$, when the limit exists.
\begin{corollary}[No natural density]\label{cor:no-natural-density}
In the situation of Proposition~\ref{prop:oscillatory}, neither
$\{n:\Delta_n(f)>0\}$ nor $\{n:\Delta_n(f)<0\}$ has a natural density.
\end{corollary}
\begin{proof}
Write the trigonometric polynomial in the proof of the proposition as
$\mathcal P(\theta)=\mu+R\cos(2\theta+\psi)$, so that
$n^{2-2\sigma}\Delta_n(f)/H^2=\mathcal P(\theta_n)+O_{x,f}(1/n)$ with
$\theta_n=\nu\log n+\phi$. Since $|\mu|<R$, there are $\epsilon>0$,
$L>0$ and closed intervals $[a_+,a_++L]$ and $[a_-,a_-+L]$ on which
$\mathcal P>\epsilon$ and $\mathcal P<-\epsilon$, respectively. Choose $n_0$ such that
the error term has absolute value less than $\epsilon$ for $n\ge n_0$.
Put $c=e^{L/\nu}>1$. For an integer $j$ and a sign $\pm$, set
$N_j^\pm=\exp((a_\pm+2\pi j-\phi)/\nu)$. An integer $n$ lies in
$[N_j^\pm,cN_j^\pm]$ exactly when $\theta_n\in[a_\pm+2\pi j,a_\pm+L+2\pi j]$.
Hence, once $N_j^\pm\ge n_0$, every integer in $[N_j^+,cN_j^+]$ has
$\Delta_n(f)>0$ and every integer in $[N_j^-,cN_j^-]$ has
$\Delta_n(f)<0$.

Let $S$ be either of the two sets and $S(y)=\#\{n\le y:n\in S\}$ for
real $y>0$. If $S(y)/y\to d_0$, then for every sequence $N\to\infty$
\[
 \frac{S(cN)-S(N)}{(c-1)N}=\frac{c\,S(cN)/(cN)-S(N)/N}{c-1}\to d_0 .
\]
Along one of the two families of blocks the numerator is the number of
integers in $(N,cN]$, which is $(c-1)N+O(1)$, so $d_0=1$. Along the
other family it is $0$, so $d_0=0$. This contradiction proves the
claim.
\end{proof}

\begin{corollary}[Fixed gaps]\label{cor:osc-fixed-gaps}
Fix positive integers $a,b$. In the intervals of
Proposition~\ref{prop:oscillatory}, the determinants
\[
 f_{n+a}f_{n+b}-f_nf_{n+a+b}
\]
have the same two logarithmic sign densities as $\Delta_n(f)$.
\end{corollary}
\begin{proof}
Keep $d,\lambda,z_n,u_n,Q,k_n,c_n$ from the proposition and its
proof. Set $\epsilon_n=f_{n+1}-f_n$ and $\kappa_n=\lambda f_n-(d+1)z_n$.
Since $\epsilon_n=z_{n+1}/(n+1)$ and
$z_{n+1}=z_n+O_x(\|u_n\|/n)$, we have
$\epsilon_n=z_n/n+O_x(\|u_n\|/n^2)$. For the second difference the exact
identity is
\[
 \epsilon_{n+1}-\epsilon_n=\frac{c_{n+1}}{n+2}f_{n+1}
    +\left(\frac{k_{n+1}}{n+2}-\frac1{n+1}\right)z_{n+1}.
\]
The two coefficients are $\lambda/(n+1)^2+O_x(n^{-3})$ and
$-(d+1)/(n+1)^2+O(n^{-3})$, respectively. From
$u_{n+1}=u_n+O_x(\|u_n\|/n)$ it follows that
$\epsilon_{n+1}-\epsilon_n=\kappa_n/n^2+O_x(\|u_n\|/n^3)$. For fixed $i\ge0$, $u_{n+i}=u_n+O_{x,i}(\|u_n\|/n)$,
so the same second difference at $n+i$ has the same leading term.
Summing twice yields
\[
 f_{n+j}=f_n+j\epsilon_n+\binom j2 \kappa_n/n^2
             +O_{x,j}(\|u_n\|/n^3)
\]
for each fixed $j\ge0$: the factor $\binom j2$ is
$\sum_{i=0}^{j-2}(j-1-i)$. In the product difference the constant and
linear terms cancel, the product of first differences contributes
$ab\epsilon_n^2$, and the coefficient of $f_n\kappa_n/n^2$ is
$\binom a2+\binom b2-\binom{a+b}2=-ab$. Hence
$n^2(f_{n+a}f_{n+b}-f_nf_{n+a+b})=
ab\,Q(f_n,z_n)+O_{x,a,b}(\|u_n\|^2/n)$. Since $ab>0$, the normalized
trigonometric polynomial has the same sign outside its finite set of
zeros, and the density argument applies.
\end{proof}

To finish Corollary~\ref{cor:real-classification}, put $\xi(t)=2t(t+1)+1$. Mao and Xiao
\cite[Theorems~3.2 and~3.6]{MaoXiao2026} proved, for $f_n=g_n(\xi(t))$
and for $f_n=v_n(\xi(t))$ and all $a,b\ge1$, that
$f_nf_{n+a+b}-f_{n+a}f_{n+b}$ is positive when $-1<t<0$ and negative
when $t$ is real and outside $[-1,0]$. Their Corollaries~3.3 and~3.7
are the case $a=b=1$, the reversed and the strict Tur\'an
inequalities. These ranges of
$\xi(t)$ are $[1/2,1)$ and $(1,\infty)$, respectively.
Appendix~\ref{sec:half-line} proves both statements directly from the
recurrences: Proposition~\ref{prop:hankel} with $r=2$, rows $n-1,n$ and
columns $0,1$ gives $f_{n-1}f_{n+1}-f_n^2>0$ on $[1/2,1)$, and
Proposition~\ref{prop:xbig} treats $x>1$. For arbitrary positive gaps
in that range, let $r_j=f_j/f_{j-1}$. Its proof gives $r_j>r_{j+1}>0$.
Thus
\[
 \frac{f_{n+a}}{f_n}=\prod_{j=1}^a r_{n+j}>
 \prod_{j=1}^a r_{n+b+j}=\frac{f_{n+a+b}}{f_{n+b}},
\]
which is the required sign after multiplication by $f_nf_{n+b}$. At $x=1$ the
two recurrences give $g_n(1)=v_n(1)=1$ for all $n$. Together with
Theorem~\ref{thm:turan} and Proposition~\ref{prop:oscillatory}, this
proves the classification stated in the introduction.

\subsection{Ordinary counting functions and varying gaps}
\label{sec:turan-counting-profile}
In the oscillatory intervals of Proposition~\ref{prop:oscillatory}, the absence
of a natural density admits a quantitative description. Keep its real constants
$\sigma,\nu,\mu,R$, where $\nu>0$ and $|\mu|<R$.
For an arbitrary nonzero real solution $f$ of either recurrence, define
\[
 L=\frac1\nu\arccos(\mu/R),\qquad T=\frac\pi\nu,\qquad
 d_- =\frac{e^L-1}{e^T-1},\qquad
 d_+=\frac{1-e^{-L}}{1-e^{-T}} .
\]
In particular $0<L<T$. Let $D$ be the continuous $T$-periodic function with
\[
 D(u)=\begin{cases}
 1-(1-d_-)e^{-u},&0\le u\le L,\\
 d_+e^{-(u-L)},& L\le u\le T.
 \end{cases}
\]

\begin{theorem}[Counting profiles for sublinear gaps]\label{thm:turan-counting-profile}
Let $a_n,b_n$ be any positive integers with $a_n+b_n=o(n)$, and put
$H_n=f_{n+a_n}f_{n+b_n}-f_n f_{n+a_n+b_n}$. There is a phase
$\alpha\in\mathbb R$, depending on the solution and its parameter, such that
\[
 \frac1N\#\{1\le n\le N:H_n<0\}=D(\log N-\alpha)+o(1).
\]
The set of all subsequential limits is $[d_-,d_+]$. For the positive sign the
corresponding profile is $1-D$ and the interval is $[1-d_+,1-d_-]$.
The logarithmic densities of the negative and positive signs are respectively
$L/T$ and $1-L/T$. If both gaps are bounded, the error in the unnormalized
count is $O(\log(2N))$. If $a_n+b_n=O(n^\eta)$ for some $0<\eta<1$,
that error is $O(N^\eta)$. All assertions apply to the ordinary Tur\'an
determinant by shifting the index by one and setting $a_n=b_n=1$.
\end{theorem}
\begin{proof}
Use the quantities $u_n=(f_n,z_n)^{\mathsf t}$, $z_n=n(f_n-f_{n-1})$,
$\kappa_n=\lambda f_n-(d+1)z_n$ and
$Q(y,z)=z^2+(d+1)yz-\lambda y^2$ from the proof of
Proposition~\ref{prop:oscillatory} and Corollary~\ref{cor:osc-fixed-gaps}.
Write $\delta f_n=f_{n+1}-f_n$ and $\delta^2f_n=\delta f_{n+1}-\delta f_n$.
The two recurrences there give
\[
 \delta f_n=z_n/n+O(\|u_n\|/n^2),\qquad
 \delta^2 f_n=\kappa_n/n^2+O(\|u_n\|/n^3).
\]
For $0\le i\le n$ the transfer matrices $I+O(1/n)$ give
$\|u_{n+i}\|\le C\|u_n\|$ by multiplying the norm bounds, and then
$\|u_{n+i}-u_n\|\le C(i/n)\|u_n\|$ by summing the increments.
Consequently, uniformly in this range,
\[
 \delta f_{n+i}=\frac{z_n}{n}+O\!\left(\frac{(i+1)\|u_n\|}{n^2}\right),\quad
 \delta^2 f_{n+i}=\frac{\kappa_n}{n^2}+O\!\left(\frac{(i+1)\|u_n\|}{n^3}\right).
\]
For $a=a_n,b=b_n$ write $H_n$ as
\[
 (f_{n+a}-f_n)(f_{n+b}-f_n)
  - f_n\sum_{i=0}^{a-1}\sum_{j=0}^{b-1}\delta^2 f_{n+i+j}.
\]
For example, the first sum equals
$a z_n/n+O(a^2\|u_n\|/n^2)$ because $\sum_{i<a}(i+1)=a(a+1)/2$.
The error in the double sum is
$O(ab(a+b)\|u_n\|/n^3)$ because
$\sum_{i<a,j<b}(i+j+1)=ab(a+b)/2$. Using $|f_n|,|z_n|\le C\|u_n\|$
and eventually $a+b\le n$ gives
\[
 \frac{n^2 H_n}{ab}=Q(f_n,z_n)+O\!\left(\frac{a+b}{n}\|u_n\|^2\right).
\]
The asymptotic formula in Proposition~\ref{prop:oscillatory} gives constants
$H>0,\psi\in\mathbb R$ with
\[
 \frac{n^{2-2\sigma}H_n}{abH^2}=
     \mu+R\cos(2\nu\log n+\psi)+O((a+b)/n).
\]
Choose $\alpha$ so the leading term is negative precisely when
$(\log n-\alpha)\bmod T\in(0,L)$. Its two zeros per period are simple.
For bounded gaps, discrepancies in sign can occur only if $\log n$ is within
$O(1/n)$ of a switching point. This puts $n$ within $O(1)$ of its exponential.
There are $O(\log(2N))$ switching points up to $N$ in the integer variable,
so the total ambiguity has that order (only switching indices in $[1/2,2N]$ can affect
large $n\le N$). Under the bound $a+b=O(n^\eta)$,
each switching point $b_0$ in the integer variable contributes
$O(1+b_0^\eta)$ candidates. The $b_0$ form two geometric progressions,
so their contribution is $O(N^\eta)$. For general $a+b=o(n)$, choose
$\varepsilon>0$. Beyond a fixed index the possible discrepancies satisfy
$|\log n-\log b_0|<\varepsilon$. The resulting two geometric families
contain at most $O(\varepsilon N+\log(2N))$ integers up to $N$, with a
uniform implied constant for small $\varepsilon$. Letting $\varepsilon$
decrease gives $o(N)$ discrepancies, including zeros of $H_n$.

Let $I$ be the $T$-periodic indicator of $(0,L)$. Replacing the integer
count of its positive-length intervals in $[1,N]$ by their combined length
costs at most $O(\log(2N))$, by the same count of endpoints. Changing
variables $x=Ne^{-v}$ in the length integral from zero to $N$ gives
\[
 \int_0^N I(\log x-\alpha)\,dx=N
    \int_0^\infty e^{-v}I(\log N-\alpha-v)\,dv.
\]
Write the last integral at argument $u$ as
$e^{-u}\int_{-\infty}^u e^t I(t)\,dt$. It defines a continuous
$T$-periodic function with $D'=I-D$ away from $0,L$ modulo $T$.
Thus $D(L)=1-(1-D(0))e^{-L}$ and $D(T)=D(L)e^{-(T-L)}$.
Setting $D(T)=D(0)$ gives
$D(0)(1-e^{-T})=e^{-(T-L)}(1-e^{-L})$ and hence $D(0)=d_-$,
$D(L)=d_+$. On $(0,L)$ the derivative is positive and on $(L,T)$
it is negative, so the range is exactly $[d_-,d_+]$.
Every phase $u$ occurs as a limit along $N=\lfloor e^{\alpha+u+jT}\rfloor$,
which proves the assertion about all subsequential limits. The logarithmic
density follows either from the logarithmic equidistribution in
Proposition~\ref{prop:oscillatory}, after deleting arbitrarily short intervals
around the two zeros, or by integrating $D'=I-D$ over a period and using
partial summation. The complement, after deleting the $o(N)$ ambiguous
indices, gives the positive sign as stated.
\end{proof}

\begin{corollary}[Uniformity in residue classes]\label{cor:ap-profile}
Under the hypotheses of Theorem~\ref{thm:turan-counting-profile},
let $1\le q\le N$ and $b$ be integers. If $q=o(N)$, then, uniformly
in $b$,
\[
 \frac qN\#\{1\le n\le N:n\equiv b\pmod q,\ H_n<0\}
 =D(\log N-\alpha)+o(1).
\]
With bounded gaps the error is $O((q/N)\log(2N/q))$. Under
$a_n+b_n=O(n^\eta)$, $0<\eta<1$, it is
$O((q/N)\log(2N/q)+N^{\eta-1})$.
For each fixed modulus the relative logarithmic density in each
class is $L/T$. The positive sign has the complementary profile
and relative logarithmic density.
\end{corollary}
\begin{proof}
At most one index in a class lies in $[1,q]$, and the length of the
part of the ideal negative set in $(0,q]$ divided by $q$ is at most
one. Above $q$ each of the two sequences of switching points in
$[q/2,2N]$ has ratio $e^T$, hence contains at most
$1+\log(4N/q)/T$ points. On every interval of length $\ell$ the
number of indices of the class differs from $\ell/q$ by at most two,
including the possible endpoint choices. The ideal set therefore
contributes $ND(\log N-\alpha)/q+O(\log(2N/q))$.

For bounded gaps each switching point contributes $O(1)$ additional
candidates. With the power bound the contribution of a point $y$ is
$O(1+y^\eta/q)$. Summing backwards in each geometric progression gives
$\sum_y y^\eta\le2(2N)^\eta/(1-e^{-\eta T})$. For sublinear gaps
and $0<\epsilon<1/2$, discard the finitely many initial indices from
the error bound in the theorem. The interval about $y$ then has length
at most $(e^\epsilon-e^{-\epsilon})y\le4\epsilon y$. The resulting
count error is $O_\epsilon(1)+O(\log(2N/q)+\epsilon N/q)$, with
the second constant independent of $\epsilon$. Multiply by $q/N$.
Since $\log(2v)/v\to0$ as $v=N/q\to\infty$, letting $\epsilon$
decrease proves the uniform limit. This estimate includes exact zeros.

For fixed $q$, let $C_b(x)$ count the indicated negative indices up to
$x$. Partial summation gives the reciprocal sum
$C_b(N)/N+\int_1^N C_b(x)x^{-2}\,dx$.
The integral of the error is $o(\log N)$ by bounding its tail by
an arbitrarily small multiple of $\int_1^N dx/x$. In the main term
put $u=\log x-\alpha$. Its mean is $L/T$ by integration of
$D'=I-D$ over a period, where $I$ is the indicator used in the proof
of the theorem. Division by the class sum $(\log N)/q+O_q(1)$ gives
the assertion. Deleting the same exceptional intervals treats the
positive sign.
\end{proof}

\begin{corollary}[Gaps proportional to the index]\label{cor:turan-linear-gaps}
Let $x<1/2$ and let $f$ be any nonzero real solution of either recurrence.
Choose $d,\lambda$ as in Proposition~\ref{prop:oscillatory} and set
$\sigma=-d/2$, $\nu=\sqrt{-\lambda-d^2/4}$, $\lambda_0=\sigma+i\nu$.
For positive integers $a_n,b_n$, let $H_n=f_{n+a_n}f_{n+b_n}-f_nf_{n+a_n+b_n}$.
Suppose $a_n/n\to A$ and $b_n/n\to B$, where $A,B\ge0$ are finite.
For $t>0$ and $w\in\mathbb C$, use $t^w=\exp(w\log t)$.  For $A,B>0$ set
\begin{align*}
 M(A,B)&=\frac{\operatorname{Re}\big((1+A)^{\lambda_0}(1+B)^{\overline{\lambda_0}}-
                      (1+A+B)^{\lambda_0}\big)}{2AB},\\
 C(A,B)&=\frac{(1+A)^{\lambda_0}(1+B)^{\lambda_0}-(1+A+B)^{\lambda_0}}{2AB}.
\end{align*}
On the axes use their continuous values, computed in the proof.
Even without convergence, if $A_n=a_n/n$ and $B_n=b_n/n$ remain bounded,
there exist $H>0$ and $\phi\in\mathbb R$, depending only on $f$ and $x$, such that
\[
 \frac{n^{2-2\sigma}H_n}{H^2a_nb_n}
 = M(A_n,B_n)+
 \operatorname{Re}\!\left(C(A_n,B_n)e^{2i(\nu\log n+\phi)}\right)+O(n^{-1}).
\]
If $(A_n,B_n)\to(A,B)$, write $M=M(A,B)$ and $R_*=|C(A,B)|$.
Then $R_*>0$. If $|M|<R_*$, all the limiting density and counting-profile
conclusions of Theorem~\ref{thm:turan-counting-profile} hold with
$T=\pi/\nu$, $L=\nu^{-1}\arccos(M/R_*)$, the corresponding
$d_-,d_+,D$ defined from these two numbers, and a phase appropriate to
this pair of ratios.
If $M>R_*$ (respectively $M<-R_*$), the determinant is strictly positive
(respectively strictly negative) for all sufficiently large $n$.
If $M=R_*$ or $M=-R_*$, the sign of $M$ has natural density one.

If $|M|<R_*$ and $|a_n/n-A|+|b_n/n-B|=O(n^{-\gamma})$ for some
$0<\gamma\le1$, the error in either unnormalized counting profile
is $O(N^{1-\gamma})$ for $\gamma<1$ and $O(\log(2N))$ for $\gamma=1$.
At tangency $|M|=R_*$, the number of exceptions to the strict sign
of $M$ up to $N$ is $O(N^{1-\gamma/2})$ under the same hypothesis.
\end{corollary}
\begin{proof}
For every $x<1/2$ the eigenvalues $\sigma\pm i\nu$ are distinct and
the proof of Proposition~\ref{prop:oscillatory} through the asymptotic
formula for $u_n$ applies. The assumption $x>\tau$ entered only in
the subsequent test $|\mu|<R$. Keep its constants $H,\theta_n$ and
put $F_{\theta}(s)=(1+s)^\sigma\cos(\theta+\nu\log(1+s))$.
Choose $C_0>0$ so that $a_n+b_n\le C_0 n$ for all large $n$.
For $0\le i\le C_0n$, the asymptotic formula for $u_{n+i}$, together with
the first and second difference formulas above, gives uniformly
\[
 \frac{f_{n+i}}{Hn^\sigma}=F_{\theta_n}(i/n)+O(1/n),\quad
 \frac{\delta f_{n+i}}{Hn^{\sigma-1}}=F'_{\theta_n}(i/n)+O(1/n),\quad
 \frac{\delta^2 f_{n+i}}{Hn^{\sigma-2}}=F''_{\theta_n}(i/n)+O(1/n).
\]
Indeed for $m=n+i$ and $s=i/n$, the normalized leading terms of
$f_m,z_m$ are the real parts of
$e^{i\theta_n}(1+s)^{\lambda_0}$ and
$\lambda_0e^{i\theta_n}(1+s)^{\lambda_0}$. Dividing the latter by
$m=n(1+s)$ yields the leading term of $\delta f_m$. Dividing
$\lambda f_m-(d+1)z_m$ by $m^2$ gives the coefficient
$\lambda-(d+1)\lambda_0=\lambda_0(\lambda_0-1)$ of
$e^{i\theta_n}(1+s)^{\lambda_0-2}$, as required for $F''$.
The derivatives through order three are bounded on $[0,C_0]$, uniformly in
$\theta$. Replacing each single and double discrete average of the differences
in the formula for $H_n$ by the corresponding integral average costs $O(1/n)$:
every mesh cell has diameter at most $2/n$. Hence, if $A_n=a_n/n$,
$B_n=b_n/n$, and $F=F_{\theta_n}$, then
\[
 \frac{n^{2-2\sigma}H_n}{H^2a_nb_n}
 =\frac{F(A_n)F(B_n)-F(0)F(A_n+B_n)}{A_nB_n}+O(1/n).
\]
The quotient extends smoothly to both axes. This follows directly by writing
it as the product of the average of $F'$ on $[0,A_n]$ with the corresponding
average on $[0,B_n]$, minus $F(0)$ times the average of $F''(s+t)$ on
their rectangle. Replacing $(A_n,B_n)$ by $(A,B)$ therefore costs $o(1)$
uniformly in phase. More precisely, on every fixed compact rectangle of
ratios the replacement has error
$O(|A_n-A|+|B_n-B|)$: rescale each integral average to the unit interval
or square and use the bounded first three derivatives of $F$.
The identity
\[
 \operatorname{Re}(e^{i\theta}U)\operatorname{Re}(e^{i\theta}V)
 =\tfrac12\operatorname{Re}(U\overline V)
   +\tfrac12\operatorname{Re}(e^{2i\theta}UV)
\]
applied to the two products therefore gives
\[
 \frac{n^{2-2\sigma}H_n}{H^2 a_n b_n}
 = M(A,B)+\operatorname{Re}\bigl(C(A,B)e^{2i\theta_n}\bigr)
    +O\bigl(n^{-1}+|A_n-A|+|B_n-B|\bigr).
\]
In the interior $C$ is nonzero because $(1+A)(1+B)>1+A+B$ and $\sigma<0$,
so the moduli of the two powers differ. On the axes one obtains
$C(0,B)=\lambda_0(1+B)^{\lambda_0-1}/2$ and the symmetric formula:
the derivative at $A=0$ of the numerator defining $C$ is
$\lambda_0[(1+B)^{\lambda_0}-(1+B)^{\lambda_0-1}]
=\lambda_0 B(1+B)^{\lambda_0-1}$.
Taking $B\to0$ gives $C(0,0)=\lambda_0/2$. For the mean, differentiation of its numerator with respect to $A$
at zero gives
\[
 M(0,B)=\frac{1}{2B}\operatorname{Re}\bigl(
 \lambda_0(1+B)^{\overline{\lambda_0}}-
 \lambda_0(1+B)^{\lambda_0-1}\bigr)\qquad(B>0).
\]
The other axis follows by symmetry of the real part. At the origin one
more derivative gives
\[
 M(0,0)=\tfrac12\operatorname{Re}
 \bigl(\lambda_0\overline{\lambda_0}-\lambda_0(\lambda_0-1)\bigr)
 =\nu^2+\sigma/2.
\]
Thus $M(0,0)=\mu$ and $|C(0,0)|=R$, recovering the previous theorem.
For $|M|<R_*$ the earlier counting argument at the two simple zeros applies
to an $o(1)$ perturbation. If $|M|>R_*$ the leading term is
bounded away from zero, proving eventual strict sign. At $|M|=R_*$
there is one double zero per period. Outside an arbitrarily short
neighborhood of it the same strict sign persists. Such neighborhoods
of phase length $\varepsilon$ contain $O(\varepsilon N+\log(2N))$ indices
up to $N$ by the geometric-block count above; taking $\varepsilon\downarrow0$
gives the density-one conclusion.

For the rates, the normalized error is $O(n^{-\gamma})$ under the
stated hypothesis. Near a zero of order $j=1$ or $2$, Taylor's formula
bounds the absolute leading term from below by a positive constant
times the $j$th power of the phase distance to its nearest zero.
A sign discrepancy can therefore occur only at distance
$O(n^{-\gamma/j})$ in $\log n$. If the switching index on the real
scale is $b$, write $n=be^t$ with $t=O(n^{-\gamma/j})$. Then $b/n\to1$,
$e^t-1=O(t)$ and hence $|n-b|=O(b^{1-\gamma/j})$.
The switching indices form at most two geometric progressions. When
$1-\gamma/j>0$, summing $O(1+b^{1-\gamma/j})$ over them up to $2N$
gives $O(N^{1-\gamma/j})$. When $j=\gamma=1$, summing $O(1)$ over
the switching indices gives $O(\log(2N))$. The error from rounding
interval endpoints is also $O(\log(2N))$. This proves all the rates.
\end{proof}

\begin{corollary}[Arbitrary gaps and the limits of a density classification]
\label{cor:turan-arbitrary-gaps}
Let $x<1/2$ and fix a nonzero real solution of either recurrence.
Use $\sigma,\nu,H,\phi$ from its asymptotic formula, and write
$\theta_j=\nu\log j+\phi$ for $j\ge1$.
For all $n,a,b\ge1$ put $m=n+a+b$,
$K_{n,a,b}=f_{n+a}f_{n+b}-f_n f_m$, and
$w_{n,a,b}=(1+ab/(nm))^\sigma$. Uniformly in the positive gaps,
\[
 \frac{K_{n,a,b}}{H^2(nm)^\sigma}
  =w_{n,a,b}\cos\theta_{n+a}\cos\theta_{n+b}
        -\cos\theta_n\cos\theta_m+O_{x,f}(n^{-1}).
\]
Given any real sequence $\Lambda_n\ge1$ and any prescribed signs
$\varepsilon_n\in\{-1,1\}$, there exist equal positive integer gaps
$a_n=b_n$ and constants $c_x,C_x>0$ with
$c_x n\Lambda_n\le a_n\le C_x n\Lambda_n$ for every $n$. Up to each integer $N\ge2$,
the sign of $K_{n,a_n,a_n}$ agrees with $\varepsilon_n$ except at
$O_{x,f}(\log(2N))$ indices. The exceptional indices can be chosen
independently of both sequences. Conversely, if $a_n+b_n=o(n)$, the
alternating pattern $\varepsilon_n=(-1)^n$ cannot be realized outside
a set of natural density zero.
\end{corollary}
\begin{proof}
Write $f_j=Hj^\sigma(\cos\theta_j+e_j)$, with $|e_j|\le C/j$.
Since $j\ge n$ for each of the four indices, the error in each product
of normalized factors is at most $2C/n+C^2/n^2$. Moreover
$(n+a)(n+b)=nm+ab$ and $\sigma<0$, so that $0<w_{n,a,b}\le1$.
Dividing the product difference by $H^2(nm)^\sigma$ gives the stated
uniform estimate.

To choose the gaps, set $\delta_\nu(u)=\nu\log(2-1/u)$ for $u\ge2$.
There exist $u_0\ge2$ and $c>0$, depending only on $\nu$, such that
$\sin \delta_\nu(u)$ has constant strict sign and $|\sin \delta_\nu(u)|\ge c/u$ for
$u\ge u_0$. Indeed, $\delta_\nu(u)$ increases to $\nu\log 2$. If the sine
of this limit is nonzero, its absolute value is bounded below on a tail.
If $\nu\log 2$ is a multiple of $\pi$, then
\[
  \frac{\nu}{2u}\le \nu\log 2-\delta_\nu(u)
       =-\nu\log(1-1/(2u))\le \frac{\nu}{u}.
\]
For $u$ sufficiently large the difference lies in $(0,\pi/2)$, and
$\sin t\ge 2t/\pi$ there, proving both assertions also in this case.

For each $n$, the half-open interval
$[u_0\Lambda_n,e^{2\pi/\nu}u_0\Lambda_n)$ contains two values $u$ for which
$\theta_n+\nu\log u=\pi/2+k\pi$, one for each parity of $k$.
At either such value,
\[
 \cos(\theta_n+\nu\log(2u-1))=(-1)^{k+1}\sin \delta_\nu(u).
\]
When $\cos\theta_n\ne0$, choose the parity so that this cosine has sign
$-\varepsilon_n\operatorname{sgn}(\cos\theta_n)$; at a zero use either
parity. Choose $n+a_n$ to be the nearest integer to $nu$ (either one at
a tie), and set $b_n=a_n$ and $m=n+2a_n$. Since $u\ge2$,
$a_n\ge n(u-1)-1/2\ge nu/4$ and $a_n\le nu$, proving the size bounds.
The perturbations of $\nu\log(nu)+\phi$ and $\nu\log(n(2u-1))+\phi$
at $n+a_n$ and $m$ are both $O_x(1/(nu))$ by the mean value theorem.

Write $F_j^\circ=f_j/(Hj^\sigma)=\cos\theta_j+e_j$. The resulting
estimates are
\[
 |F_{n+a_n}^\circ|\le C/(nu),\qquad
 \left|F_m^\circ-(-1)^{k+1}\sin \delta_\nu(u)\right|\le C/(nu).
\]
For every sufficiently large $n$, this second error is smaller than
$c/(2u)$. Thus $F_m^\circ$ has the chosen sign and $|F_m^\circ|\ge c/(2u)$
even when the scale sequence is unbounded. If
$|\cos\theta_n|>C_1/n$, choose $C_1$ large enough that $F_n^\circ$ has
its sign and $|F_n^\circ|\ge1/n$. The exact normalized determinant is
\[
 \frac{K_{n,a_n,a_n}}{H^2(nm)^\sigma}
    =w_{n,a_n,a_n}(F_{n+a_n}^\circ)^2-F_n^\circ F_m^\circ.
\]
Its first term is between zero and $C^2/(n^2u^2)$, while the second
product has magnitude at least $c/(2nu)$. The latter dominates for
large $n$, uniformly in $u$, and its negative has sign $\varepsilon_n$.

It remains to count $|\cos\theta_n|\le C_1/n$. For large $n$, the
distance from $\theta_n$ to some $\pi/2+k\pi$ is at most $2C_1/n$.
Set $t_k=\exp((\pi/2+k\pi-\phi)/\nu)$. Then
$|\log(n/t_k)|\le2C_1/(\nu n)$ and consequently
$|n-t_k|=n|1-\exp(\log(t_k/n))|=O_{x,f}(1)$. For large $n\le N$
only $t_k\in[1/2,2N]$ matter. They form a geometric progression of
ratio $e^{\pi/\nu}$, hence there are $O_x(\log(2N))$ centers, each
contributing at most $O_{x,f}(1)$ integers. This also counts all zeros
among the exceptional determinants.

Finally suppose $a_n+b_n=o(n)$. The formula on the two axes in
Corollary~\ref{cor:turan-linear-gaps} gives the normalized determinant
as $P(\nu\log n+\phi)+o(1)$, where
$P(\theta)=M(0,0)+\operatorname{Re}(C(0,0)e^{2i\theta})$ and
$C(0,0)=(\sigma+i\nu)/2\ne0$. Hence there is a closed phase interval
of positive length on which $P$ has constant sign and absolute value
bounded below. Periodicity gives arbitrarily large multiplicative
blocks $[Y,c_0Y]$, with $c_0>1$ fixed, on which all integer
determinants have this one sign. At least $(c_0-1)Y/2-O(1)$ indices
in each such block disagree with $(-1)^n$. At
$N=\lfloor c_0Y\rfloor$ their proportion has limit inferior along these
blocks at least $(c_0-1)/(2c_0)>0$.
\end{proof}

\begin{proposition}[The repeated root at the endpoint]
\label{prop:turan-repeated-root}
Fix $x=1/2$ and a nonzero real solution of either recurrence. There
is an integer $N$, depending on the solution and the recurrence, such
that for every $n\ge N$ and every pair of positive integers $a,b$,
\[
 f_{n+a}f_{n+b}-f_nf_{n+a+b}<0 .
\]
Moreover $n^2\Delta_n(f)/f_n^2\to-d/2$, where $d=1$ for
\eqref{eq:grec} and $d=2$ for \eqref{eq:vrec}.
\end{proposition}
\begin{proof}
Use $z_n=n(f_n-f_{n-1})$, $u_n=(f_n,z_n)^{\mathsf T}$, and the transfer
matrix $T_n$ from the proof of Proposition~\ref{prop:oscillatory}.
Put $\sigma=-d/2$. At $x=1/2$ we have $\lambda=-d^2/4=-\sigma^2$,
so, with the same matrix $\mathsf A$ as in that proof,
\[
 J=\mathsf A-\sigma I=\begin{pmatrix}-\sigma&1\\-\sigma^2&\sigma\end{pmatrix},
 \qquad J^2=0,\qquad n^{\mathsf A}=n^\sigma(I+J\log n).
\]
Consequently $\|n^{-\mathsf A}\|\,\|n^{\mathsf A}\|
=O((1+\log n)^2)$. Set $w_n=n^{-\mathsf A}u_n$. In its transformed
transfer matrix the first-order terms cancel:
\[
 (n+1)^{-\mathsf A}T_n n^{\mathsf A}
 = n^{-\mathsf A}\big[(1+1/n)^{-\mathsf A}T_n\big]n^{\mathsf A}
 = I+E_n,\qquad \|E_n\|=O((1+\log n)^2/n^2).
\]
Here $(1+1/n)^{-\mathsf A}=I-\mathsf A/n+O(n^{-2})$ and
$T_n=I+\mathsf A/n+O(n^{-2})$. The series of norms converges.
The product and its inverse are bounded because each factor is invertible
and, for large $n$, $\|(I+E_n)^{-1}-I\|\le2\|E_n\|$.
Thus $w_n$ is bounded, and summing $w_{k+1}-w_k=E_kw_k$ from $n$ to infinity
gives a limit $c$ with $\|w_n-c\|=O((1+\log n)^2/n)$ by integral
comparison. The uniform inverse bound and $u_1\ne0$ imply $c\ne0$.

Write $c=(c_1,c_2)^{\mathsf T}$ and set $b_0=c_2-\sigma c_1$.
Since $Jc=b_0(1,\sigma)^{\mathsf T}$, multiplying back by
$I+J\log n$ gives
\begin{align*}
 n^{-\sigma}f_n&=c_1+b_0\log n+O((1+\log n)^3/n),\\
 n^{-\sigma}z_n&=\sigma(c_1+b_0\log n)+b_0+O((1+\log n)^3/n).
\end{align*}
If $b_0\ne0$, the first expression eventually has the sign of $b_0$.
If $b_0=0$, then $c_1\ne0$ because $c\ne0$, and it eventually has the
sign of $c_1$. In both cases $z_n/f_n\to\sigma$.

The identity $n^2\Delta_n(f)=Q(f_n,z_n)+O(\|u_n\|^2/n)$ from the
proof of Proposition~\ref{prop:oscillatory} used only the recurrence.
Dividing by $f_n^2$ is valid on this tail, where $\|u_n\|/|f_n|$ is bounded.
Since $Q(1,\sigma)=\sigma^2+(d+1)\sigma-\lambda=\sigma<0$,
we obtain the stated limit and $\Delta_n(f)<0$ eventually.
Choose $N$ so that $f_n$ has constant strict sign and $\Delta_n(f)<0$
for $n\ge N$. Define $s_j=|f_j|/|f_{j-1}|$ for $j\ge N+1$.
Then $\Delta_j(f)<0$ gives $s_j<s_{j+1}$ for $j\ge N+1$. Therefore
for $n\ge N$ and every $a,b\ge1$,
\[
 \frac{|f_{n+a}|}{|f_n|}
   =\prod_{j=1}^a s_{n+j}
   <\prod_{j=1}^a s_{n+b+j}
   =\frac{|f_{n+a+b}|}{|f_{n+b}|}.
\]
All four factors $f_n,f_{n+a},f_{n+b},f_{n+a+b}$ have the same strict
sign, so this inequality gives the claimed strict sign of their product
difference.
\end{proof}

\begin{proposition}[Eventual signs for every solution above the endpoint]
\label{prop:turan-real-roots}
Let $x>1/2$ and let $f$ be a nonzero real solution of either recurrence.
The following signs hold simultaneously for all $a,b\ge1$ once
$n\ge N_{x,f}$, for the determinant
$K_{n,a,b}=f_{n+a}f_{n+b}-f_nf_{n+a+b}$.
\begin{enumerate}
\item If $1/2<x<1$, the sign is strictly negative.
\item If $x>1$, the sign is strictly negative on a one-dimensional
space of initial data with the zero solution removed. It is strictly
positive for every initial pair outside that space.
\item If $x=1$, put $d=1$ for \eqref{eq:grec} and $d=2$ for
\eqref{eq:vrec}. Set $c=f_1-f_0$ and
$L=f_0+c\sum_{j=1}^\infty j^{-d-1}$. The determinant vanishes for
constant solutions ($c=0$); its eventual strict sign is that of $cL$
if $cL\ne0$ and is negative if $c\ne0$ and $L=0$.
In fact, if $c\ne0$ and $cL\le0$, then $K_{n,a,b}<0$ for all $n\ge0$, $a,b\ge1$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $x>1/2$ the matrix $\mathsf A$ in the proof of
Proposition~\ref{prop:oscillatory} has distinct real eigenvalues
$\alpha>\beta$, the roots of $t^2+dt-\lambda=0$. We first construct
solutions $F,G$ whose logarithmic difference ratios
$n(F_n-F_{n-1})/F_n$ and $n(G_n-G_{n-1})/G_n$ tend to $\alpha$ and
$\beta$, respectively.

In the eigenbasis $(1,\alpha)^{\mathsf T},(1,\beta)^{\mathsf T}$ write
the coordinates of the transfer vector as $(h_n,k_n)$. Its matrix is
$I+\operatorname{diag}(\alpha,\beta)/n+U_n$, where every entry of
$U_n$ is $O_x(n^{-2})$. Start far enough out with $h_{n_0}=1$, $k_{n_0}=0$.
If $|r_n|\le1$ for $r_n=k_n/h_n$, then
\[
 \frac{h_{n+1}}{h_n}=1+\alpha/n+O_x(n^{-2}),\qquad
 r_{n+1}=\frac{(1+\beta/n)r_n+O_x(n^{-2})}
                   {1+\alpha/n+O_x(n^{-2})}.
\]
The denominator is positive for large $n$. With $e=(\alpha-\beta)/2>0$
the second identity gives
$|r_{n+1}|\le(1-e/n)|r_n|+C_x/n^2$. Choose $n_0$ so that
$0<1-e/n<1$ and $C_x/n^2<e/n$ throughout. Induction keeps $|r_n|\le1$.
For each fixed $K\ge n_0$, iteration gives
\[
 |r_{n+1}|\le |r_K|\prod_{j=K}^n(1-e/j)+C_x\sum_{j=K}^n j^{-2}.
\]
The product tends to zero since its logarithm is at most
$-e\sum_{j=K}^n j^{-1}$. Letting $K\to\infty$ shows $r_n\to0$.
The successive ratios of $n^{-\alpha}h_n$ are $1+O_x(n^{-2})$ and
positive, so their product has a strictly positive limit. Scaling by
a constant, the resulting solution has
$F_n=h_n(1+r_n)\sim n^\alpha$ and
$n(F_n-F_{n-1})/F_n=(\alpha+\beta r_n)/(1+r_n)\to\alpha$.
The transfers are invertible, so this solution extends to the initial index.

On a tail on which $F_n>0$ set
\[
 S_n=\sum_{j=n}^\infty\frac{1}{(j+1)^{d+1}F_jF_{j+1}},
 \qquad G_n=F_n S_n.
\]
Put $s=\alpha-\beta=d+2\alpha>0$. The summand is asymptotic to
$j^{-1-s}$, so comparison with the integral of $t^{-1-s}$ gives
$S_n\sim n^{-s}/s$ and $G_n\sim n^\beta/s$. Furthermore
\[
 W_n:=F_nG_{n+1}-F_{n+1}G_n
 =F_nF_{n+1}(S_{n+1}-S_n)=-(n+1)^{-d-1}.
\]
In either original recurrence the coefficient of $-f_{n-1}$ in $f_{n+1}$
is $\gamma_n=(n/(n+1))^{d+1}$. Write $\eta^{\ast}_n$ for the coefficient of $f_n$.
Then $F_n(G_{n+1}-\eta^{\ast}_nG_n+\gamma_nG_{n-1})=W_n-\gamma_nW_{n-1}=0$.
Thus $G$ also extends to a solution, independent of $F$ since $W_n\ne0$.
Using $S_{n-1}-S_n=1/(n^{d+1}F_{n-1}F_n)$ yields
\[
 \frac{n(G_n-G_{n-1})}{G_n}
 =\frac{n(F_n-F_{n-1})}{F_n}-\frac{1}{n^dF_n^2S_n}
 \longrightarrow \alpha-s=\beta.
\]
This construction only requires $s>0$, and includes integer gaps
between the exponents.

Every nonzero solution is a linear combination of $F,G$. Since
$G_n/F_n\to0$, it has constant strict sign on a tail, and
$z_n/f_n\to t$ with $t=\alpha$ when the coefficient of $F$ is nonzero
and $t=\beta$ otherwise. As in the repeated-root proof,
$n^2\Delta_n(f)/f_n^2\to Q(1,t)=t$, using $t^2+dt=\lambda$.
When $1/2<x<1$ both roots are negative. When $x>1$, $\lambda>0$
and $\beta<0<\alpha$, giving the claimed one-dimensional exception.

For $x=1$ the transfer recurrence for $z_n$ reduces exactly to
$z_{n+1}=(n/(n+1))^d z_n$. Thus $z_n=c/n^d$ and
$f_n=f_0+c\sum_{j=1}^n j^{-d-1}$. If $L=0$ and $c\ne0$, then
$f_n=-c\sum_{j>n}j^{-d-1}\sim -(c/d)n^{-d}$, so $z_n/f_n\to-d$ and
$n^2\Delta_n(f)/f_n^2\to-d$. For $cL\ne0$ put $p=d+1$.
Substituting $f_{n-1}=f_n-cn^{-p}$ and $f_{n+1}=f_n+c(n+1)^{-p}$
gives
\[
 \Delta_n(f)=cf_n\big(n^{-p}-(n+1)^{-p}\big)
                    +c^2 n^{-p}(n+1)^{-p}.
\]
Here $n^{-p}-(n+1)^{-p}\sim p n^{-p-1}$ and $p>1$, so
$n^{p+1}\Delta_n(f)\to p c L\ne0$. If $c=0$, $f$ is constant.

For the all-index assertion let $c\ne0$ and $cL\le0$. Then
$|f_n|=|L|+|c|\sum_{j>n}j^{-d-1}$. With $t=e^{-u}$ and $d$ integrations
by parts,
$\int_0^1 t^{j-1}(-\log t)^d\,dt=\int_0^\infty e^{-ju}u^d\,du=d!/j^{d+1}$.
Summing the nonnegative integrands and the geometric series yields
$|f_n|=\int_{[0,1]}t^n\,d\omega(t)$, where
\[
 d\omega(t)=|L|\,d\delta_1(t)+
       \frac{|c|(-\log t)^d}{d!(1-t)}\,dt\qquad(0<t<1\text{ for the density})
\]
and $\delta_1$ denotes unit mass at $1$. The sequence $f_n$ has the sign
of $-c$ throughout, so symmetrizing the difference of products gives
\[
 -K_{n,a,b}=\tfrac12\iint(st)^n(s^a-t^a)(s^b-t^b)\,d\omega(s)d\omega(t)>0.
\]
Indeed the integrand is nonnegative and strictly positive for distinct
$s,t$ in $(0,1)$, where the density of $\omega$ is positive.

In every strict case the adjacent determinant thus has constant strict
sign and the terms $f_n$ themselves have constant strict sign eventually.
The positive ratios $|f_{j+1}|/|f_j|$ are then strictly increasing
for negative adjacent determinants and strictly decreasing for positive
ones. Multiplying the inequalities for $a$ ratios at distance $b$, as
in Proposition~\ref{prop:turan-repeated-root}, gives the asserted strict
sign for every $a,b\ge1$ on the same tail.
\end{proof}

\appendix
\section{Signs of the Tur\'an determinants on the half-line \texorpdfstring{$x\ge1/2$}{x at least one half}}\label{sec:half-line}
This appendix proves the third and fifth rows of Corollary~\ref{cor:real-classification} directly from the recurrences \eqref{eq:vrec} and \eqref{eq:grec}. These signs were obtained earlier by Mao and Xiao in the variable $t$ with $x=2t(t+1)+1$. Their Theorems~3.2 and~3.6 \cite{MaoXiao2026} give the signs of all $f_nf_{n+a+b}-f_{n+a}f_{n+b}$ with $a,b\ge1$, which are the minors of order two of the Hankel matrix $(f_{i+j}(x))_{i,j\ge0}$, and their Corollaries~3.3 and~3.7 treat the determinants $\Delta_n$. On $[1/2,1)$ the argument below writes $f_n(x)$ as the moments of an explicit probability measure and obtains the positivity of the minors of every order. The first lemma gives the convolution formulas of Sun \cite[Eq.~(1.1)]{Sun2026} at the parameter $t=-q$, derived from the two recurrences. Here $(a)_j=a(a+1)\cdots(a+j-1)$, with $(a)_0=1$.

\begin{lemma}[Convolution formulas]\label{lem:conv}
Let \(q\) be a real number and \(x=1-2q(1-q)\). For every \(n\ge0\),
\[
 g_n(x)=\sum_{j=0}^n\left(\frac{(q)_j}{j!}\right)^2
           \frac{(1-q)_{n-j}}{(n-j)!},\qquad
 v_n(x)=\sum_{j=0}^n\left(\frac{(q)_j}{j!}\right)^2
           \left(\frac{(1-q)_{n-j}}{(n-j)!}\right)^2 .
\]
\end{lemma}
\begin{proof}
Let \(\theta=z\,d/dz\) act on formal power series in \(z\), and for a
real number \(a\) put \(F_a(z)=\sum_{j\ge0}((a)_j/j!)^2z^j\). Its
coefficients \(c_j=((a)_j/j!)^2\) satisfy
\((j+1)^2c_{j+1}=(a+j)^2c_j\) for every \(j\ge0\); this holds also
when \(a\) is a nonpositive integer and the series terminates. The
relation is equivalent to
\begin{equation}\label{eq:conv-hyp}
 \theta^2F_a=z(\theta+a)^2F_a .
\end{equation}
Put \(\kappa=(x+1)/2=1-q+q^2\). Comparing the coefficients of
\(z^{n+1}\) shows that a series \(C=\sum_{n\ge0}c_nz^n\) satisfies
\begin{equation}\label{eq:conv-g}
 \theta^2C=z(2\theta^2+2\theta+\kappa)C-z^2(\theta+1)^2C
\end{equation}
if and only if \((n+1)^2c_{n+1}=(2n(n+1)+\kappa)c_n-n^2c_{n-1}\) for
all \(n\ge0\), with \(c_{-1}=0\), and that it satisfies
\begin{equation}\label{eq:conv-v}
 \theta^3C=z(2\theta+1)(\theta^2+\theta+x)C-z^2(\theta+1)^3C
\end{equation}
if and only if \((n+1)^3c_{n+1}=(2n+1)(n(n+1)+x)c_n-n^3c_{n-1}\) for
all \(n\ge0\). These are the recurrences of \(g_n(x)\) and \(v_n(x)\),
and for \(n=0\) they give the initial values \(g_1=\kappa g_0\) and
\(v_1=xv_0\). Since \((1-z)^{q-1}=\sum_{m\ge0}(1-q)_mz^m/m!\), the two
sums in the statement are the coefficients of \(z^n\) in
\[
 G=(1-z)^{q-1}F_q,\qquad P=F_qF_{1-q},
\]
and both series have constant term \(1\). It therefore suffices to
prove that \(G\) satisfies \eqref{eq:conv-g} and \(P\) satisfies
\eqref{eq:conv-v}.

\emph{The series \(G\).} Equation \eqref{eq:conv-g} reads \(\Lambda C=0\)
with \(\Lambda=(1-z)^2\theta^2-2z(1-z)\theta+z(z-\kappa)\). Put
\(\beta=(1-q)z/(1-z)\). Then
\(\theta\bigl((1-z)^{q-1}F\bigr)=(1-z)^{q-1}(\theta+\beta)F\) for every
series \(F\), and \(\theta\beta=(1-q)z/(1-z)^2\). Hence
\[
 \Lambda\bigl((1-z)^{q-1}F\bigr)=(1-z)^{q-1}
 \Bigl[(1-z)^2(\theta+\beta)^2-2z(1-z)(\theta+\beta)+z(z-\kappa)\Bigr]F .
\]
Expanding \((\theta+\beta)^2=\theta^2+2\beta\theta+\theta\beta+\beta^2\),
the operator in brackets is
\[
 (1-z)^2\theta^2-2qz(1-z)\theta+(1-q-\kappa)z+q^2z^2
 =(1-z)\bigl[(1-z)\theta^2-2qz\theta-q^2z\bigr],
\]
because \(1-q-\kappa=-q^2\). The last bracket annihilates \(F_q\) by
\eqref{eq:conv-hyp} with \(a=q\).

\emph{The series \(P\).} Write \(\tilde q=1-q\), \(F=F_q\),
\(\tilde F=F_{\tilde q}\) and \(\alpha=z/(1-z)\), so that
\(\theta\alpha=\alpha(1+\alpha)\). By \eqref{eq:conv-hyp},
\(\theta^2F=\alpha(2q\,\theta F+q^2F)\) and
\(\theta^2\tilde F=\alpha(2\tilde q\,\theta\tilde F+\tilde q^2\tilde F)\).
Put
\[
 P=F\tilde F,\qquad R=(\theta F)\tilde F-F(\theta\tilde F),\qquad
 S=(\theta F)(\theta\tilde F),\qquad \delta=q-\tilde q .
\]
Then \(q+\tilde q=1\), \(q^2+\tilde q^2=x\), \(q^2-\tilde q^2=\delta\)
and \(\delta^2=2x-1\). Since \(\theta P=(\theta F)\tilde F+F(\theta\tilde F)\),
the two mixed factors $(\theta F)\tilde F$ and $F(\theta\tilde F)$ equal
$(\theta P+R)/2$ and $(\theta P-R)/2$, respectively. In
$\theta^2P=(\theta^2F)\tilde F+2S+F\theta^2\tilde F$,
$\theta R=(\theta^2F)\tilde F-F\theta^2\tilde F$ and
$\theta S=(\theta^2F)(\theta\tilde F)+(\theta F)(\theta^2\tilde F)$,
substitution gives
\begin{align*}
 \theta^2P&=\alpha(\theta P+\delta R+xP)+2S,\\
 \theta R&=\alpha(R+\delta\,\theta P+\delta P),\\
 \theta S&=\alpha\bigl(2S+\tfrac12x\,\theta P-\tfrac12\delta R\bigr).
\end{align*}
Apply \(\theta\) to the first relation, substitute the other two, and
then eliminate \(S\) by means of
\(2S=\theta^2P-\alpha(\theta P+\delta R+xP)\). The coefficient of \(R\)
is \(\delta(\alpha(1+\alpha)+\alpha^2-\alpha-2\alpha^2)=0\).
The coefficients of $\theta^2P$, $\theta P$, and $P$, respectively, are
\[
 3\alpha,\quad
 \theta\alpha+\alpha^2\delta^2+2\alpha x-2\alpha^2,\quad
 x\theta\alpha+\alpha^2\delta^2-2\alpha^2x .
\]
With $\theta\alpha=\alpha+\alpha^2$ this gives
\[
 \theta^3P=3\alpha\,\theta^2P
   +\bigl[(1+2x)\alpha+2(x-1)\alpha^2\bigr]\theta P
   +\bigl[x\alpha+(x-1)\alpha^2\bigr]P ,
\]
where \(\delta^2=2x-1\) was used. Multiplying by \((1-z)^2\) gives
\[
 (1-z)^2\theta^3P=3z(1-z)\theta^2P
   +\bigl[(1+2x)z-3z^2\bigr]\theta P+(xz-z^2)P .
\]
Expanding $(2\theta+1)(\theta^2+\theta+x)
=2\theta^3+3\theta^2+(2x+1)\theta+x$ and
$(\theta+1)^3=\theta^3+3\theta^2+3\theta+1$ in \eqref{eq:conv-v},
then collecting the $\theta^3P$ terms on the left, gives precisely this
equation.
\end{proof}

\begin{proposition}[Hankel minors]\label{prop:hankel}
For \(1/2\le x<1\), let \(f=g\) or \(f=v\). For all integers
\(r\ge1\), \(0\le i_1<\cdots<i_r\), and \(0\le j_1<\cdots<j_r\),
\[
 \det[\,f_{i_a+j_b}(x)\,]_{1\le a,b\le r}>0.
\]
\end{proposition}
\begin{proof}
Set $q=(1-\sqrt{2x-1})/2$, so $0<q\le1/2$ and $x=1-2q(1-q)$.
By Lemma~\ref{lem:conv},
\[
 f_n(x)=\sum_{j=0}^n
    \left(\frac{(q)_j}{j!}\right)^2
    \left(\frac{(1-q)_{n-j}}{(n-j)!}\right)^\ell ,
 \qquad \ell=1\ (f=g),\quad\ell=2\ (f=v).
\]
For $a,b>0$ define $\mathrm B(a,b)=\int_0^1 s^{a-1}(1-s)^{b-1}\,ds$.
Choose independent random variables \(L,S\) on \((0,1)\) with
density \(s^{q-1}(1-s)^{-q}/\mathrm B(q,1-q)\).
For \(g\) take \(W=1\). For \(v\) choose \(W\) independent of \(L,S\)
with density \(s^{-q}(1-s)^{q-1}/\mathrm B(1-q,q)\).
Set \(Z=LS+(1-L)W\) and write $\mathbb E$ for expectation. The beta integral gives
\[
 \mathbb E[L^j(1-L)^{n-j}]
   =\frac{(q)_j(1-q)_{n-j}}{n!},\qquad
 \mathbb E[S^j]=\frac{(q)_j}{j!},\qquad
 \mathbb E[W^h]=\left(\frac{(1-q)_h}{h!}\right)^{\ell-1}.
\]
Indeed, the first quotient of beta integrals is
$\mathrm B(q+j,1-q+n-j)/\mathrm B(q,1-q)$.
The beta relation $\mathrm B(a+1,b)=a\mathrm B(a,b)/(a+b)$ and its
version with $a,b$ exchanged give the displayed factors by iteration.
Expanding and then using independence gives
\[
 \mathbb E[Z^n]=\sum_{j=0}^n \binom{n}{j}
  \frac{(q)_j(1-q)_{n-j}}{n!}\,
  \frac{(q)_j}{j!}\left(\frac{(1-q)_{n-j}}{(n-j)!}\right)^{\ell-1}
 = f_n(x).
\]
The law \(\mu\) of \(Z\) charges every open interval in \((0,1)\).
Indeed for \(W=1\) any \(z\in(0,1)\) is the image of the interior
point \(S=z/2,\ L=(1-z)/(1-z/2)\). For \(v\) take the interior
point \(S=W=z,\ L=1/2\). Continuity and strictly positive densities
give the assertion.

Andr\'eief's integration identity \cite{Forrester} has the following direct derivation here. Put $I=\int_{(0,1)^r}\det[u_b^{i_a}]\det[u_b^{j_a}]
\prod_b d\mu(u_b)$. In the determinant expansions write the terms as
$\prod_b u_b^{i_{\pi(b)}+j_{\rho(b)}}$ and integrate each variable.
For fixed $\pi$, putting $\kappa=\rho\circ\pi^{-1}$ changes this
product of integrals to $\prod_a f_{i_a+j_{\kappa(a)}}(x)$ and its
sign to $\operatorname{sgn}\kappa$. Summing over $\rho$, then over $\pi$,
gives $I=r!\det[f_{i_a+j_b}(x)]$. The integrand is symmetric under
permuting the $u_b$ and vanishes on the diagonals, so
\[
 \det[\,f_{i_a+j_b}(x)\,]
  =\int_{0<u_1<\cdots<u_r<1}
     \det[u_b^{i_a}]_{a,b=1}^{r}\,
     \det[u_b^{j_a}]_{a,b=1}^{r}\prod_{b=1}^{r}d\mu(u_b).
\]
The integrand vanishes if two variables coincide. Both determinants
are positive on the indicated simplex. To see this for exponents
\(e_1<\cdots<e_r\), nonvanishing follows because any nontrivial
linear combination of \(r\) monomials has at most \(r-1\) distinct
positive roots. Divide by the lowest monomial and apply Rolle's
theorem to its derivative, inducting on the number of nonzero
coefficients. The determinant therefore has constant sign on this
connected simplex. At \(u_b=s^{r-b+1}\) as \(s\downarrow0\), the
identity permutation gives the unique lowest power of \(s\) by
strict rearrangement of the two exponent lists. Its coefficient is
positive. The product measure assigns positive mass to a product of
\(r\) ordered disjoint intervals, proving the strict inequality.
\end{proof}

\begin{proposition}\label{prop:xbig}
Let \(x>1\) and \(f=g\) or \(f=v\). Then \(f_n(x)>0\) and \(f_n(x)^2>f_{n-1}(x)f_{n+1}(x)\) for every \(n\ge1\).
\end{proposition}
\begin{proof}
For each integer $n\ge0$ define the pair $(\gamma_n,s_n)$ by the
two cases below. Subtract $f_n$ from both sides of the recurrence for
$f_{n+1}$ and collect the coefficients of $f_n-f_{n-1}$ and $f_n$.
This gives
\[
 f_{n+1}-f_n=\gamma_n(f_n-f_{n-1})+s_nf_n,
\]
where
\[
 (\gamma_n,s_n)=
 \begin{cases}
 ((n/(n+1))^2,(x-1)/(2(n+1)^2)),&f=g,\\
 ((n/(n+1))^3,(2n+1)(x-1)/(n+1)^3),&f=v.
 \end{cases}
\]
At \(n=0\) the relation holds with \(\gamma_0=0\), so that \(f_{-1}\) does not occur.
The initial values \(f_0=1,\ f_1=1+s_0\) and \(s_n>0\) imply, by induction
on \(n\), that \(f_n>0\) and \(f_n-f_{n-1}>0\). Its relative increments
\(w_n=f_n/f_{n-1}-1\) satisfy \(w_{n+1}=s_n+\gamma_nw_n/(1+w_n)\).
The positive fixed point \(\beta_n\) of this map is the positive
root of
\[
 \frac{w^2}{s_n}+
 \left(\frac{1-\gamma_n}{s_n}-1\right)w-1=0.
\]
In each family \(1/s_n\) and \((1-\gamma_n)/s_n\) increase strictly.
For $g$ they are respectively $2(n+1)^2/(x-1)$ and $2(2n+1)/(x-1)$.
For $v$, after multiplying by $x-1>0$, the two expressions are
$(n+1)^3/(2n+1)$ and
$3(2n+1)/4+1/[4(2n+1)]$. Their derivatives with $n$ replaced by
$u\ge0$ are
\[
 \frac{(u+1)^2(4u+1)}{(2u+1)^2}>0,\qquad
 \frac32-\frac{1}{2(2u+1)^2}\ge1 .
\]
Hence, at every \(w>0\), the fixed-point polynomial of index \(n+1\)
exceeds that of index \(n\). In particular it is positive at
\(\beta_n\). Since it is a convex quadratic with value \(-1\) at \(0\), it is negative on \([0,\beta_{n+1})\), and this gives
\(\beta_{n+1}<\beta_n\). For \(n=0\) we have \(\gamma_0=0\), so the map is
constant and \(w_1=s_0=\beta_0\).
If \(w_n>\beta_n\) with \(n\ge1\), then strict monotonicity of the map
gives \(w_{n+1}>\beta_n\), and the positivity of its fixed-point
polynomial at \(w_n\), which is equivalent to
\(s_n+\gamma_nw_n/(1+w_n)<w_n\), gives \(w_{n+1}<w_n\). Thus
\(\beta_n<w_{n+1}<w_n\). Since \(w_1=\beta_0>\beta_1\) and
\(w_{n+1}>\beta_n>\beta_{n+1}\) whenever \(w_n>\beta_n\), induction
shows \(w_n>\beta_n\), and therefore \(w_{n+1}<w_n\), for every
\(n\ge1\). As all \(f_n\) are positive, \(w_{n+1}<w_n\) is equivalent to
\(f_{n+1}f_{n-1}<f_n^2\).

\end{proof}

\begin{corollary}[Exact range for positive moment measures]\label{cor:moment-domain}
For either polynomial family $f$, the sequence $(f_n(x))_{n\ge0}$ has
a positive Borel representing measure on $\mathbb R$ precisely when
$1/2\le x\le1$. The same parameter range holds when the measure is
required to be supported on $[0,\infty)$ or on $[0,1]$.
The representing measure is then unique, supported
on $[0,1]$, and equals the law constructed in the proof of
Proposition~\ref{prop:hankel} for $x<1$. At $x=1$ it is the point mass
at $1$. Every finite principal Hankel block is positive semidefinite
exactly on $[1/2,1]$, in the sense that outside this range some
principal block of order two has negative determinant. The Hankel
matrix is totally nonnegative (all its minors are
nonnegative) exactly on $[1/2,1]$, and strictly totally positive
(all its minors are positive) exactly on $[1/2,1)$.
\end{corollary}
\begin{proof}
Suppose $f_j(x)=\int_{\mathbb R}t^j\,d\omega(t)$ for every $j\ge0$.
For any $k\ge0$, Cauchy--Schwarz applied to $t^k,t^{k+1}$ gives
\[
 f_{2k+1}(x)^2\le f_{2k}(x)f_{2k+2}(x).
\]
Thus even one odd index with $\Delta_{2k+1}(f;x)>0$ rules out every
positive measure on the real line. For $x\le\tau_f$ or $x>1$,
Corollary~\ref{cor:real-classification} gives $\Delta_1(f;x)>0$.
For $\tau_f<x<1/2$, the proof of Corollary~\ref{cor:no-natural-density}
gives intervals $[Y,cY]$ with $c>1$ fixed and $Y$ arbitrarily large
on which all the integer indices have positive determinants.
Their lengths $(c-1)Y$ tend to infinity, so they contain odd integers.
In each case the $2$-by-$2$ principal Hankel minor with row and column
indices $k,k+1$ is $-\Delta_{2k+1}(f;x)<0$.

If $1/2\le x<1$, Proposition~\ref{prop:hankel} gives both the measure
and strict positivity. At $x=1$ induction in \eqref{eq:grec} and
\eqref{eq:vrec} gives $f_n(1)=1$, so the unit point mass works and all
minors of size at least two vanish. In either case $0\le f_n(x)\le1$.
Any positive measure on $\mathbb R$ with these moments therefore satisfies
\[
 (1+\varepsilon)^{2k}\omega(\{t:|t|\ge1+\varepsilon\})
 \le \int_{\mathbb R}t^{2k}\,d\omega(t)=f_{2k}(x)\le1 .
\]
Letting $k\to\infty$ and taking the union over $\varepsilon=1/j$,
$j\ge1$, gives support in $[-1,1]$. On that interval the moments agree
with those of the stated measure on $[0,1]$.
Uniform polynomial approximation on $[-1,1]$ then gives equality of
integrals of all continuous functions, which determines both finite
Borel measures.
\end{proof}

\begin{theorem}[Real exponents and endpoint weights]\label{thm:continuous-minors}
Fix $1/2\le x<1$, $q=(1-\sqrt{2x-1})/2$, and let $\mu_f$ be the
representing measure of $f=g$ or $f=v$. Put $\beta_g=q$ and $\beta_v=2q$.
For real $y,h$ define the possibly infinite integral
\[
 K_f(y,h)=\int_0^1 z^y(1-z)^h\,d\mu_f(z).
\]
It is finite if and only if $y>-1$ and $h>-\beta_f$. For any integer
$r\ge1$ and strictly increasing real lists $s_1<\cdots<s_r$ and
$t_1<\cdots<t_r$ satisfying $s_1+t_1>-1$, one has
\[
 \det[K_f(s_i+t_j,h)]_{i,j=1}^r>0\qquad(h>-\beta_f).
\]
More generally let $A,B,C,D$ be nonnegative real numbers with
$A+B>0$ and $C+D>0$, and let $y,h$ be real. For arbitrary strictly increasing
real lists $s_1<\cdots<s_r$ and $t_1<\cdots<t_r$, every entry of the
following determinant is finite exactly when
\[
 y+A s_1+C t_1>-1,\qquad h-B s_r-D t_r>-\beta_f .
\]
Throughout this domain one has
\[
 \det\big[K_f(y+A s_i+C t_j,\ h-B s_i-D t_j)\big]_{i,j=1}^r>0 .
\]
For nonnegative integers $k,j$, $K_f(k,j)=(-1)^j\nabla_+^j f_k(x)$,
where $\nabla_+ f_k=f_{k+1}-f_k$ and $\nabla_+^0$ is the identity.
In particular each sequence of signed forward differences has a strictly
totally positive Hankel matrix.
\end{theorem}
\begin{proof}
Use the independent beta variables $L,S,W$ and $Z=LS+(1-L)W$
in Proposition~\ref{prop:hankel}. For $a,b>0$ a beta variable
$Y$ with parameters $(a,b)$ has density
$y^{a-1}(1-y)^{b-1}/\mathrm B(a,b)$. Thus near $0$ its density
lies between positive constants times $y^{a-1}$. Integrating shows that
for $0<\varepsilon<1/2$ its probability of lying below $\varepsilon$
lies between positive constants times $\varepsilon^a$. The same argument
applied to $1-Y$ gives exponent $b$ at the other end. Also
$\mathbb E[Y^u(1-Y)^w]<\infty$ exactly when $u>-a$ and $w>-b$,
by integrating separately near $0$ and $1$.

First let $0<d<1$. Since $U+V\ge U^qV^{1-q}$ for $U,V>0$,
\[
 \mathbb E[Z^{-d}]
 \le \mathbb E[L^{-qd}(1-L)^{-(1-q)d}]
       \,\mathbb E[S^{-qd}]\,\mathbb E[W^{-(1-q)d}]<\infty .
\]
The factors are finite by $qd<q$, $(1-q)d<1-q$, including the case
$W=1$. Conversely $Z\le S+1-L$. Independence gives a constant
$c>0$ such that, for all sufficiently small $\varepsilon>0$,
\[
 \mathbb P(Z<\varepsilon)\ge
 \mathbb P(S<\varepsilon/2)\mathbb P(1-L<\varepsilon/2)
 \ge c\,\varepsilon^{q+(1-q)} .
\]
For $0<Y<1$ and $d>0$, the identity
$Y^{-d}=1+d\int_Y^1 t^{-d-1}\,dt$ and Tonelli's theorem give
\[
 \mathbb E[Y^{-d}]=1+d\int_0^1 t^{-d-1}\mathbb P(Y<t)\,dt .
\]
Applied to $Y=Z$, it proves divergence for all $d\ge1$.

For $g$, $1-Z=L(1-S)$, so independence and the beta integrals give
$\mathbb E[(1-Z)^{-d}]<\infty$ exactly when
$d<\min(q,1-q)=q$. For $v$ use
$1-Z=L(1-S)+(1-L)(1-W)$. Applying
$U+V\ge 2\sqrt{UV}$ and independence gives
\[
 \mathbb E[(1-Z)^{-d}]
 \le 2^{-d}\mathbb E[L^{-d/2}(1-L)^{-d/2}]
       \,\mathbb E[(1-S)^{-d/2}]\,\mathbb E[(1-W)^{-d/2}] .
\]
For $0<d<2q$, each factor is finite since $d/2<q\le1-q$.
For the converse use $1-Z\le L+(1-W)$. The two events
$L<\varepsilon/2$ and $1-W<\varepsilon/2$ are independent and each
has probability at least a positive constant times $\varepsilon^q$.
The integral identity applied to $Y=1-Z$ thus gives divergence at every
$d\ge2q$. Finally $(1-z)^h$ is bounded above and below by positive
constants on $(0,1/2]$, and $z^y$ has that property on $[1/2,1)$.
Splitting the integral proves both necessary and sufficient conditions
for $K_f(y,h)$.

For the determinant assertion write
$U(z)=z^A(1-z)^{-B}$ and $V(z)=z^C(1-z)^{-D}$ on $0<z<1$.
Their logarithmic derivatives are $A/z+B/(1-z)>0$ and
$C/z+D/(1-z)>0$, respectively. Against the measure
$z^y(1-z)^h\,d\mu_f(z)$ the integral of $U(z)^{s_i}V(z)^{t_j}$
is the $(i,j)$ entry of the displayed matrix. The smallest exponent
of $z$ occurs at $(1,1)$ and the smallest exponent of $1-z$ at $(r,r)$.
The integrability test just proved is therefore necessary and sufficient
for all entries to be finite. Under these conditions each term in the
product of the two determinant expansions has finite absolute integral:
its integral is a product of $r$ entries of this matrix.
The permutation calculation in Proposition~\ref{prop:hankel} now gives
the integral over $0<z_1<\cdots<z_r<1$ of the two alternants with
entries $U(z_j)^{s_i}$ and $V(z_j)^{t_i}$ against the product measure.
For each real increasing list $e_1<\cdots<e_r$, the functions $z^{e_i}$
still have a positive alternant on the ordered simplex. Indeed after
division by the lowest power, differentiation leaves at most $r-1$
distinct powers with nonzero coefficients, so the same Rolle induction
works. At $u_b=t^{r-b+1}$, $0<t<1$, transposing an inversion in a
permutation strictly decreases its exponent of $t$. The identity term
therefore has the unique smallest real exponent and positive coefficient.
The sign holds on the entire connected chamber of strictly increasing
positive arguments by nonvanishing. It applies to both increasing lists
$U(z_j)$ and $V(z_j)$. Each ordered product of disjoint open intervals
of positive length has positive product measure since the weight is
strictly positive in the interior and $\mu_f$ charges every such interval.
This proves strict positivity. Taking $A=C=1$, $B=D=0$, and $y=0$ yields
the single-weight assertion. Finally the binomial expansion gives
\[
 K_f(k,j)=\sum_{l=0}^j(-1)^l\binom{j}{l} f_{k+l}(x)
         =(-1)^j\nabla_+^j f_k(x),
\]
which proves the last assertion.
\end{proof}

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{turan\_determinants/} of that
archive, and the paths below are relative to it.

The script \nolinkurl{verify_turan_real_roots.py} checks the exact formulas at $x=1$ and two cases with integral exponent differences. A further check compares the two discriminants symbolically and samples
the choice of gaps on linear and varying scales, including the resonance
$\nu\log 2=\pi$.
The program \texttt{verify\_turan.py} compares recurrence values and
the asymptotic sign profiles at fixed, square-root and linear gaps.
The accompanying output records the samples near a zero separately.
The program \texttt{verify\_turan\_moments.py} independently checks
the recurrence against the beta convolution with exact fractions, evaluates
integer weighted minors with one or both endpoint exponents varying, and tests the tail lemma and its left-endpoint
equality examples. These finite calculations illustrate the stated cases. The sign and
density statements follow from the estimates in the proofs.

The script \texttt{independent/check\_turan.py}, written for the
revision of December 2026 without reference to the programs above,
generates both families with exact rational numbers. It confirms
Theorem~\ref{thm:turan} for $n<260$ at nineteen parameters, the signs in
Corollary~\ref{cor:real-classification} for $n<400$,
Proposition~\ref{prop:all-initial-turan} at its four endpoints,
Lemma~\ref{lem:conv} and $13\,328$ Hankel minors. In floating point with
$N=3\cdot10^6$ it reproduces the densities of
Proposition~\ref{prop:oscillatory},
Theorem~\ref{thm:turan-counting-profile} and
Corollary~\ref{cor:ap-profile} modulo seven to within $10^{-3}$.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical exploration, preparation
of the text, revision of arguments and computational checks. Claude assisted with
an independent verification pass in December 2026 and with the programs
in \texttt{independent/}. The
supplement records the scope of the calculations. The manuscript
does not claim formal verification of the proofs.

\end{document}